\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,enumitem,array}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\OT}{\mathrm{OT}}
\newcommand{\LSE}{\operatorname{LSE}}
\newcommand{\Ptime}{\mathsf{P}}
\newcommand{\BPP}{\mathsf{BPP}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\PH}{\mathsf{PH}}
\newcommand{\AM}{\mathsf{AM}}
\newcommand{\coAM}{\mathsf{coAM}}
\providecommand{\coNP}{\mathsf{coNP}}
\newcommand{\SZK}{\mathsf{SZK}}
\newcommand{\PP}{\mathsf{PP}}
\newcommand{\pcHVPZK}{\mathsf{pcHVPZK}_1}
\newcommand{\CeqP}{\mathsf{C_{=}P}}
\newcommand{\PS}{\mathsf{PSPACE}}
\newcommand{\eps}{\varepsilon}
\newcommand{\defeq}{\mathrel{:=}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\tow}{\operatorname{tow}}
\newcommand{\Ham}{\mathrm{Ham}}
\newcommand{\SSAT}{\mathrm{SSAT}}
\newcommand{\CH}{\mathsf{CH}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cD}{\mathcal{D}}

\title{\bfseries From Statistical Difference to Causal Distance:\\
Multi-Bit $k$-Cut Coupling, $\SZK$ Collapse, and the $\PS$ Frontier}
\author{Sebastian Ben Daniel\\ \small Ben-Gurion University of the Negev\\ \small\texttt{sebastia@post.bgu.ac.il}}
\date{27 December 2026}

\begin{document}
\maketitle

\begin{abstract}
For two multi-bit randomized circuits $F,G\colon\{0,1\}^N\to\{0,1\}^m$ on $N$ ordered fair bits and a set $C\subseteq[N-1]$ of $k$ cuts, the \emph{$k$-cut causal distance} $d_C(F,G)$ is the minimum probability that $F(X)\ne G(Y)$ over couplings that preserve uniform block marginals at the cuts in $C$. At $k=0$, $d_\varnothing$ is total variation distance, whose promise gap problem is Sahai and Vadhan's canonical $\SZK$-complete problem; at $k=N-1$, $d_{[N-1]}$ is full causal distance, which is $\PS$-complete even at constant gap and $m=1$. We chart the transition between these endpoints.
\begin{enumerate}
\item \emph{Constant-cut $\SZK$ collapse.} For every fixed $k\ge0$, every cut set $C$ of size $k$, and every $\delta$ with $1/\operatorname{poly}(N)\le\delta\le1-1/\operatorname{poly}(N)$, distinguishing $d_C(F,G)\le c_k\delta^{2k+2}/(N+\log(2/\delta))^k$ from $d_C(F,G)\ge\delta$ is $\SZK$-complete. For the stricter Yes threshold $d_C(F,G)=0$ and $\delta$ in the same range, the problem is in $\SZK$ and is hard for problems with public-coin honest-verifier perfect zero-knowledge proofs with perfect completeness (such as Graph Isomorphism and Quadratic Residuosity); at $k=0$ this hardness is due to Sahai and Vadhan. Black-box reductions from statistical difference to the exact-zero problem are limited: if a deterministic or perfectly complete randomized black-box reduction makes $q_{\mathrm{red}}$ oracle queries and its output circuits make $q_{\mathrm{eval}}$ queries per evaluation, then it cannot map statistical difference with thresholds $2^{-n}$ and $1-2^{-n}$ on samplers with $r\ge n+\log_2(q_{\mathrm{red}}+S_k\,q_{\mathrm{eval}})$ random bits to the exact-zero problem, where $S_k=\operatorname{poly}(N,1/\delta)$ is the size of the branching tree ($S_0=1$). Some condition of this kind on $r$ is necessary: at $r=n$ and $k=0$ there is such a reduction with three queries per evaluation. The upper bound is an explicit polynomial-size branching-tree sampler analyzed via Hall's defect theorem and Bhattacharyya fidelity; it contrasts sharply with \emph{exact} $k$-cut equivalence, which already leaves $\PP$ relative to an oracle at $k=1$. Unless $\PH$ collapses to $\Sigma_2\Ptime$, the gap problem is neither $\NP$-hard nor $\PS$-hard under many-one reductions for any constant $k$, and for $k=O(\log N)$ at constant $\delta$ it has statistical zero-knowledge proofs with quasi-polynomial-time verifier and simulator.
\item \emph{Simultaneous tightness and two-sided barrier.} Using Ingster's $\chi^2$ second-moment method on paired-Rademacher mixtures, we show that for $\delta\le1/2$ the single-cut branching multiplicity $s=O((t+\log(1/\delta))/\delta^2)$ cannot be lowered below $c\,t/\delta^2$: for every $\xi\in(0,1)$, every $\eta\in(0,1/2)$ and every $s\le(t\ln2-\ln(32/\eta^2))/(4\delta^2)$ there are pairs of families of $2^t$ suffix laws at one-cut distance at least $(1-\xi)\delta$ whose $s$-sample mixtures are within total variation $\eta$ of each other. So for gaps below $1/2$ the multiplicity is optimal up to a constant factor when $t\ge C\log(1/\delta)$. A $D$-ary block variant shows that for every fixed $\eps\in(0,1/4]$, no sampler of the form $F\mapsto F^{(s)}$ separates the two-sided constant-gap promise $d_{\{t\}}\le\eps$ from $d_{\{t\}}\ge1-\eps$. This reflects a real jump: an exact identity for $1$-cut distance of additive shares of a 3-XOR witness, $d_{\{t\}}(F,G)=1-\E_z[\widetilde{\operatorname{val}}(\phi_z)^r]$, together with H\aa stad's 3-LIN theorem, makes the two-sided problem ($\gamma$ versus $1-\gamma$ for any fixed $\gamma\in(0,1/2)$) $\NP$-hard at output length $m=O(\log N)$ and $\AM$-hard at polynomial output length. So at one cut it is in neither $\SZK$ nor $\coAM$ unless $\PH=\Sigma_2\Ptime$.
\item \emph{Black-box output-length dichotomy.} For constant output length $m=O(1)$ and constant $k$, additive $\eps$-approximation of $d_C(F,G)$ lies in $\BPP$ using $O_{k,m,\eps}(1)$ black-box queries via a recursive covering-number bound for nested $W_1$ metrics. At $m=O(\log N)$ output bits, $k=0$ remains in $\BPP$ with $\operatorname{poly}(N,1/\eps)$ queries, whereas $k=1$ jumps unconditionally to $\Omega(2^{N/4})$ adaptive black-box queries---even though the white-box circuit problem with a small Yes threshold is in $\SZK$. For two-sided constant gaps at one cut, the white-box problem moves from $\BPP$ at $m=O(1)$ to $\NP$-hard at $m=O(\log N)$.
\item \emph{Boolean outputs.} For $m=1$, one cut is in $\BPP$ even at inverse-polynomial accuracy, with $O(\eps^{-4})$ queries, while at that accuracy two cuts are $\SZK$-complete and three cuts are $\AM$-hard, through a Reed--Solomon and Hadamard embedding of colours into biases. At constant accuracy, a packing whose separation does not decay across levels and a collision argument show that $\tow_{k-1}(\Omega(1/\eps))$ black-box queries are necessary, so the tower height $k-1$ of the covering-number algorithm cannot be lowered; at $\log^*N+O(1)$ cuts, constant-gap testing needs $2^{\Omega(N)}$ queries. For exact thresholds, an identity with $k$-alternation stochastic satisfiability makes one cut $\PP^{\NP}$-hard and $k$ cuts $\Pi_{2k}\Ptime$-hard, while one cut lies in $\PP^{\PP^{\PP}}$.
\item \emph{Polynomial space for every cut set.} For \emph{arbitrary} cut sets $C\subseteq[N-1]$ of any size $k\in\{0,\ldots,N-1\}$ and any additive accuracy $\eps\ge1/\operatorname{poly}(N)$, approximating $d_C(F,G)$ to within $\eps$ lies in $\PS$, proved via nested log-domain Sinkhorn scaling whose errors accumulate purely additively across cut levels.
\end{enumerate}
\end{abstract}

\section{Introduction and summary of results}\label{sec:intro}

Given two Boolean circuits $F,G\colon\{0,1\}^N\to\{0,1\}^m$ evaluated on independent fair coins, two foundational distance problems sit at opposite ends of interactive complexity:
\begin{itemize}
\item With \emph{no temporal structure} ($0$ cuts), the optimal-coupling distance $d_\varnothing(F,G)$ is the total variation distance between $F(U_N)$ and $G(U_N)$, that is, Statistical Difference ($\mathrm{SD}$), complete for $\SZK$ \cite{SV03}.
\item With \emph{full temporal structure} ($N-1$ cuts), where couplings must copy or flip each bit $X_i$ using only the past prefixes $(X_{<i},Y_{<i})$, the causal distance $d(F,G)=d_{[N-1]}(F,G)$ is $\PS$-complete even for $1$-bit balanced circuits at gap $0$ versus $\frac12-\frac\lambda N$ for every $\lambda>\frac12$~\cite{CORE,OV}.
\end{itemize}
Between them lies the hierarchy of \emph{$k$-cut causal distances} $d_C(F,G)$ for cut sets $C=\{t_1<\cdots<t_k\}\subseteq[N-1]$, introduced for Boolean outputs in~\cite{RANK}: couplings may permute whole blocks of bits between consecutive cuts, so $d_{\{t\}}(F,G)$ is the $1$-Wasserstein distance between the empirical laws of suffix distributions $\{F_p\}_{p\in\{0,1\}^t}$ and $\{G_q\}_{q\in\{0,1\}^t}$ under the ground metric $\TV$, and $d_C$ iterates this construction $k$ times.

For \emph{exact} equivalence ($d_C=0$ vs.\ $d_C>0$), even a single cut climbs rapidly in the counting hierarchy: single-cut equivalence is $\CeqP$-hard, lies in $\CeqP^{\CeqP}=\mathsf E_2$, and is separated from $\PP$ by an oracle~\cite{RANK}; general $k$-cut equivalence lies in $\mathsf E_{k+1}$, where $\mathsf E_0=\Ptime$ and $\mathsf E_{j+1}=\CeqP^{\mathsf E_j}$ (compare the two iterated multisets of residual output laws level by level, each comparison being the vanishing of a sum of squares of differences of counts), and a recent preprint of Kuosa~\cite{Kuosa} announces that it is $\mathsf E_{k+1}$-complete for every fixed number $k$ of specified cuts, already for Boolean outputs. For approximation, \cite[Section~5.4]{RANK} estimates the distance for one and two cuts of Boolean decision trees by sampling; Section~\ref{sec:blackbox} extends that to any constant number of cuts and constant output length in the black-box model. It is therefore natural to ask what happens to the \emph{gap} problem for multi-bit $k$-cut causal distance: does $1$-cut distance already jump to $\AM$, $\mathsf{IP}[2]$, or the polynomial hierarchy, or does it stay in $\SZK$?

We chart six regimes (Table~\ref{tab:landscape}); Section~\ref{sec:boolean} treats Boolean outputs separately (Table~\ref{tab:boolean}).

\begin{table}[h]
\centering
\footnotesize
\begin{tabular}{@{}p{0.2\textwidth}p{0.2\textwidth}p{0.3\textwidth}p{0.22\textwidth}@{}}
\toprule
Regime & $k=0$ ($\TV$) & Constant $k\ge1$ ($d_C$) & $k=N-1$ ($d$) \\
\midrule
Black-box, $m=O(1)$ & $O_m(\eps^{-2})$ queries ($\BPP$) & $O_{k,m,\eps}(1)$ queries (Thm.~\ref{thm:const-m-bpp}) & $\ge2^{N/4}$ queries~\cite[Thm.~7.1]{RANK} \\
Black-box, $m=O(\log N)$ & $\operatorname{poly}(N,1/\eps)$ ($\BPP$) & $\Omega(2^{N/4})$ queries (Thm.~\ref{thm:log-m-lower}) & $\ge2^{N/4}$ queries \\
Circuits, $m=\operatorname{poly}(N)$, $\frac{\delta^{2k+2}}{\operatorname{poly}}$ vs.\ $\delta$ & $\SZK$-complete~\cite{SV03} & $\SZK$-complete (Thm.~\ref{thm:kcut-szk}) & $\PS$-complete~\cite{CORE} \\
Circuits, $m=\operatorname{poly}(N)$, $0$ vs.\ $\delta$ & $\in\SZK$, $\pcHVPZK$-hard~\cite{SV03} & $\in\SZK$, $\pcHVPZK$-hard (Thms.~\ref{thm:exact-zero-hard},~\ref{thm:bb-zero-barrier}) & $\PS$-complete~\cite{CORE} \\
Circuits, $m=\operatorname{poly}(N)$, $\gamma$ vs.\ $1-\gamma$ & $\SZK$-complete for $\gamma<\frac{3-\sqrt5}2$~\cite{SV03} & $\AM$-hard, $\in\PS$; $\NP$-hard at $m=O(\log N)$ (Thm.~\ref{thm:twosided-am-hard}) & $\PS$-complete~\cite{CORE} \\
Circuits, exact ($0$ vs.\ $>0$) & $\CeqP$-complete & $\in\mathsf E_{k+1}$, $\notin\PP^A$ at $k=1$, $m=1$~\cite{RANK} & $\PS$-complete~\cite{CORE} \\
\bottomrule
\end{tabular}
\caption{Complexity of $k$-cut causal distance across output lengths, gaps, and models. In the third row the Yes threshold is $\delta^2/(512S_k)$ of Theorem~\ref{thm:kcut-szk} and $1/\operatorname{poly}(N)\le\delta\le1-1/\operatorname{poly}(N)$; the fourth row has Yes threshold $0$ and $\delta$ in the range of Theorem~\ref{thm:exact-zero-hard}. In the fifth row, $\mathrm{SD}^{\gamma,1-\gamma}$ is in the polarizing regime of~\cite{SV03} exactly when $\gamma<(1-\gamma)^2$.}
\label{tab:landscape}
\end{table}

\paragraph{Overview of techniques.}
\begin{enumerate}
\item \emph{Hall--Bhattacharyya branching-tree reduction (Section~\ref{sec:szk}).} Given a cut at $t$, draw one prefix $p\in\{0,1\}^t$ and $s$ independent suffixes, outputting $(F(p,y^{(1)}),\ldots,F(p,y^{(s)}))$. The resulting mixture $\cP^{(s)}=\frac1{2^t}\sum_p\mu_p^{\otimes s}$ is $s$-Lipschitz in $d_{\{t\}}$: $\TV(\cP^{(s)},\cQ^{(s)})\le s\,d_{\{t\}}(F,G)$. Conversely, when $d_{\{t\}}(F,G)\ge\delta$, Hall's defect theorem extracts sets $A,B\subseteq\{0,1\}^t$ with $(|A|-|B^c|)/2^t\ge\delta/2$ such that $\TV(\mu_p,\nu_q)>\delta/2$ on $A\times B$. Fidelity tensorization $F(\mu_p^{\otimes s},\nu_q^{\otimes s})<e^{-\delta^2 s/8}$ lets an explicit union-intersection event $E=\bigcup_{p\in A}\bigcap_{q\in B}E_{p,q}$ beat the $2^t$ union bound at $s=\lceil\frac{8}{\delta^2}(t\ln 2+\ln(4/\delta))\rceil$, yielding $\TV(\cP^{(s)},\cQ^{(s)})\ge\delta/4$. Iterating across $k$ cuts keeps the top-level gap at $\delta/4$ (no exponential decay in $k$) with total tree size $S_k=O_k\bigl(((N+\log(2/\delta))/\delta^2)^k\bigr)$, and one direct product reduces directly to $\mathrm{SD}^{1/3,2/3}$.
\item \emph{Paired-Rademacher and $D$-ary $\chi^2$ lower bounds (Section~\ref{sec:ingster}).} By swapping expectations over the random distributions and the $s$-tuple $z$, the $\chi^2$-divergence of a mixture of $2^t$ paired-Rademacher distributions factors exactly as $\frac1{M^2}\sum_{p,p'}(1+4\delta^2\langle\eps_p,\eps_{p'}\rangle/L)^s-1$. The diagonal term $2^{-t}(1+4\delta^2)^s$ stays small for all $s\le(t\ln 2-\omega(1))/(4\delta^2)$, so for $\delta\le1/2$ the multiplicity $\Theta(t/\delta^2)$ is needed to separate pairs at distance $(1-\xi)\delta$. Replacing signs by $D$-ary block choices shows that for every fixed $\eps\in(0,1/4)$ and every $s\ge1$, either a far pair ($d_{\{t\}}\ge1-\eps$) looks uniform under $F^{(s)}$ (small $s$) or a padded near pair ($d_{\{t\}}\le\eps$) becomes nearly disjoint under $F^{(s)}$ (large $s$).
\item \emph{Exact zero and the 3-XOR identity (Sections~\ref{sec:exact-zero} and~\ref{sec:twosided-hard}).} For Yes threshold $0$, a backward hybrid over the rounds of a perfect zero-knowledge protocol gives samplers that are identical on Yes instances and $\Omega(1/r)$ apart on No instances; a slice-polynomial argument rules out black-box reductions from statistical difference with few oracle queries once the samplers use slightly more than $n$ random bits, and a three-sample reduction shows that this restriction is needed. For two-sided gaps, splitting a 3-XOR witness across the two prefixes as $w=w_L\oplus w_R$ and printing Arthur's challenge $z$ in the output forces any good matching to preserve $z$ and gives $d_{\{t\}}(F,G)=1-\E_z[\widetilde{\operatorname{val}}(\phi_z)^r]$ exactly.
\item \emph{Recursive covering numbers vs.\ prefix collisions (Section~\ref{sec:blackbox}).} On a compact metric space of diameter $1$ with $\eta$-covering number $N_\eta$, empirical $W_1$ concentrates at rate $2\eta+\sqrt{N_\eta}/(2\sqrt r)$. Iterating this over $k$ nested measure spaces keeps sample complexity $O_{k,m,\eps}(1)$ whenever $m=O(1)$. By contrast, at $m=\lceil\log_2 L\rceil+1=O(\log N)$, the paired-Rademacher distributions become exact circuit samplers whose prefix-matching collision bound forces $\Omega(2^{t/2})$ adaptive queries.
\item \emph{Nested log-domain Sinkhorn scaling in $\PS$ (Section~\ref{sec:pspace}).} Exact multi-bit $d_{\{t\}}$ reduces to $2^t\times 2^t$ minimum-weight bipartite matching, with entries that are themselves recursively defined; computing it exactly in polynomial space would need a space-efficient algorithm for weighted bipartite matching on $2^t$ vertices, which we avoid. Passing to entropic regularization in log-domain dual potentials $(a^{(t)},b^{(t)})$, we prove a self-contained $15$-line sandwich $\OT(W)-\sqrt{2(\eta+\ln M)/T}\le\frac1\eta\Phi(a^{(T)},b^{(T)})\le\OT(W)+\frac{\ln M}{\eta}$ with no rounding step and $\ell_\infty$-Lipschitz updates. Evaluating approximate nested costs $\widetilde W$ directly prevents multiplicative error blowup across levels, yielding total stack depth $O(k^3N/\eps^3)$ and $\PS$ membership for \emph{all} cut sets $C\subseteq[N-1]$.
\item \emph{Boolean outputs (Section~\ref{sec:boolean}).} With one cut the distance is a one-dimensional $W_1$ distance, estimated by sorting sampled biases. A bias embedding $B_m(c;j,u)=\mathbf 1[u<2j+E(c)_j]$, with $E$ a Reed--Solomon code concatenated with the Hadamard code, turns $m$-bit equality into one-cut Boolean distance with a constant-factor distortion, so the multi-bit results above transfer to Boolean outputs with two extra cuts. Sparse set designs with overlaps $\frac1{4j^2}$ give packings whose separation stays above $\frac{8}{3\pi}$ of its initial value at every level. A disjoint-interval gadget gives the exact stochastic-satisfiability identity.
\end{enumerate}

\section{Definitions and branching-tree samplers}\label{sec:def}

Let $N,m\ge1$ and let $F,G\colon\{0,1\}^N\to\{0,1\}^m$ be functions (presented as Boolean circuits in white-box models or via evaluation oracles in black-box models). Write $U_r$ for the uniform distribution on $\{0,1\}^r$, and $\TV(\mu,\nu)=\frac12\sum_x|\mu(x)-\nu(x)|$ for total variation distance.

\begin{definition}[multi-bit $k$-cut causal distance]\label{def:kcut}
For a cut set $C=\{t_1<\cdots<t_k\}\subseteq[N-1]$ (put $t_0=0$, $t_{k+1}=N$, and block lengths $\ell_j=t_j-t_{j-1}$ for $1\le j\le k+1$), define $d_C(F,G)\in[0,1]$ recursively on $k=|C|$:
\begin{itemize}
\item For $k=0$ ($C=\varnothing$), $d_\varnothing(F,G):=\TV\bigl(F(U_N),\,G(U_N)\bigr)$.
\item For $k\ge1$, put $t=t_1$ and $C'=C-t:=\{t_2-t,\ldots,t_k-t\}\subseteq[N-t-1]$. Writing $F_p(y)=F(p,y)$ and $G_q(y)=G(q,y)$ for $(p,y)\in\{0,1\}^t\times\{0,1\}^{N-t}$,
\[
 d_C(F,G)\ :=\ \min_{\pi\in\Pi(U_t,U_t)}\E_{(p,q)\sim\pi}\bigl[d_{C'}(F_p,G_q)\bigr]
 \ =\ \min_{\sigma\in S_{\{0,1\}^t}}\frac{1}{2^t}\sum_{p\in\{0,1\}^t}d_{C'}(F_p,G_{\sigma(p)}).
\]
\end{itemize}
\end{definition}

Equality of the minimum over couplings $\pi\in\Pi(U_t,U_t)$ and over bijections $\sigma\in S_{\{0,1\}^t}$ holds by the Birkhoff--von Neumann theorem, since $\pi\mapsto\E_\pi[d_{C'}(F_p,G_q)]$ is linear on $2^{-t}$ times the Birkhoff polytope. Equivalently, $d_C(F,G)=\min\Pr[F(X)\ne G(Y)]$ over $C$-bicausal couplings of $(U_N,U_N)$ (couplings preserving uniform marginals on each block $B_j=\{t_{j-1}+1,\ldots,t_j\}$ given all earlier blocks). By induction on $k$, $d_C$ is a pseudometric on $\{0,1\}^m$-valued functions on $\{0,1\}^N$; at $C=[N-1]$ it coincides with full causal distance $d(F,G)$, and at $m=1$ it coincides with the Boolean cut distance of~\cite{RANK}.

\begin{definition}[branching-tree sampler]\label{def:branch-sampler}
Given $F\colon\{0,1\}^N\to\{0,1\}^m$, a cut set $C=\{t_1<\cdots<t_k\}\subseteq[N-1]$, and branching multiplicities $\mathbf s=(s_1,\ldots,s_k)\in\mathbb Z_{\ge1}^k$, define a circuit $F^{(\mathbf s)}$ inductively on $k$:
\begin{itemize}
\item For $k=0$, $F^{()}:=F$.
\item For $k\ge1$, write $\mathbf s=(s_1,\mathbf s')$ with $\mathbf s'=(s_2,\ldots,s_k)$ and define
\[
 F^{(\mathbf s)}\bigl(p,y^{(1)},\ldots,y^{(s_1)}\bigr)\ :=\ \Bigl((F_p)^{(\mathbf s')}(y^{(1)}),\;\ldots,\;(F_p)^{(\mathbf s')}(y^{(s_1)})\Bigr),
\]
where $p\in\{0,1\}^{t_1}$ and $y^{(1)},\ldots,y^{(s_1)}$ are independent uniform inputs for $(F_p)^{(\mathbf s')}$ (with cut set $C-t_1$).
\end{itemize}
\end{definition}

Putting $S_k:=\prod_{j=1}^k s_j$ (with $S_0=1$), the circuit $F^{(\mathbf s)}$ evaluates $F$ at $S_k$ leaves, has output length $mS_k$, input length $\sum_{j=1}^{k+1}(\prod_{i<j}s_i)\ell_j\le NS_k$, and circuit size at most $S_k|F|$, constructible deterministically in time $O(S_k|F|)$.

\section{Hall--Bhattacharyya amplification and $\SZK$-completeness}\label{sec:szk}

We first isolate the single-step mixture amplification lemma for the $1$-Wasserstein distance over $(\cP(\Omega),\TV)$.

\begin{lemma}[one-step mixture amplification]\label{lem:one-step}
Let $\mu_1,\ldots,\mu_M$ and $\nu_1,\ldots,\nu_M$ be probability distributions on a finite set $\Omega$, and put $W:=\min_{\sigma\in S_M}\frac1M\sum_{p=1}^M\TV(\mu_p,\nu_{\sigma(p)})$. For every integer $s\ge1$, let $\cP^{(s)}=\frac1M\sum_{p=1}^M\mu_p^{\otimes s}$ and $\cQ^{(s)}=\frac1M\sum_{q=1}^M\nu_q^{\otimes s}$ on $\Omega^s$. Then:
\begin{enumerate}
\item[(a)] $\TV(\cP^{(s)},\cQ^{(s)})\le s\,W$.
\item[(b)] For every $\gamma\in(0,W)$,
\[
 \TV(\cP^{(s)},\cQ^{(s)})\ \ge\ \frac{W-\gamma}{1-\gamma}-M(1-\gamma^2)^{s/2}\ \ge\ (W-\gamma)-Me^{-\gamma^2 s/2}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\sigma\in S_M$ attain $W$. By convexity of $\TV$ and subadditivity on product measures ($\TV(\mu^{\otimes s},\nu^{\otimes s})\le s\,\TV(\mu,\nu)$),
\[
 \TV(\cP^{(s)},\cQ^{(s)})\ \le\ \frac1M\sum_{p=1}^M\TV(\mu_p^{\otimes s},\nu_{\sigma(p)}^{\otimes s})
 \ \le\ \frac1M\sum_{p=1}^M s\,\TV(\mu_p,\nu_{\sigma(p)})\ =\ s\,W.
\]

(b) Let $H_\gamma$ be the bipartite graph on $[M]\times[M]$ with an edge $(p,q)$ iff $\TV(\mu_p,\nu_q)\le\gamma$, and let $r$ be the size of a maximum matching in $H_\gamma$. Extending this matching arbitrarily to a bijection $\sigma\in S_M$ gives $W\le\frac1M(r\gamma+(M-r))=\gamma+(1-\gamma)\frac{M-r}{M}$, so $\frac{M-r}{M}\ge\frac{W-\gamma}{1-\gamma}$. By K\"onig's theorem, $H_\gamma$ has a vertex cover $C_L\cup C_R$ with $|C_L|+|C_R|=r$. Setting $A=[M]\setminus C_L$, $N=N_{H_\gamma}(A)\subseteq C_R$, and $B=[M]\setminus N$, we obtain
\[
 \frac{|A|-|N|}{M}\ \ge\ \frac{M-|C_L|-|C_R|}{M}\ =\ \frac{M-r}{M}\ \ge\ \frac{W-\gamma}{1-\gamma},
\]
and $\TV(\mu_p,\nu_q)>\gamma$ for every $(p,q)\in A\times B$. Note $A\ne\varnothing$ and $B\ne\varnothing$ because $W>\gamma$.

For any two distributions $\mu,\nu$ on $\Omega$, the Bhattacharyya fidelity $F(\mu,\nu):=\sum_x\sqrt{\mu(x)\nu(x)}$ satisfies
\begin{multline*}
 \TV(\mu,\nu)
 =\frac12\sum_x\bigl|\sqrt{\mu(x)}-\sqrt{\nu(x)}\bigr|\bigl(\sqrt{\mu(x)}+\sqrt{\nu(x)}\bigr)\\
 \le\frac12\sqrt{2-2F(\mu,\nu)}\,\sqrt{2+2F(\mu,\nu)}
 =\sqrt{1-F(\mu,\nu)^2}
\end{multline*}
by Cauchy--Schwarz, so $F(\mu,\nu)\le\sqrt{1-\TV(\mu,\nu)^2}$. By multiplicativity on product distributions, every $(p,q)\in A\times B$ satisfies
\[
 F(\mu_p^{\otimes s},\nu_q^{\otimes s})\ =\ F(\mu_p,\nu_q)^s\ <\ (1-\gamma^2)^{s/2}\ \le\ e^{-\gamma^2 s/2}.
\]
For each $(p,q)\in A\times B$ put $E_{p,q}=\{z\in\Omega^s:\mu_p^{\otimes s}(z)>\nu_q^{\otimes s}(z)\}$, so that
\[
 \mu_p^{\otimes s}(E_{p,q}^c)+\nu_q^{\otimes s}(E_{p,q})
 \ =\ \sum_{z\in\Omega^s}\min\bigl(\mu_p^{\otimes s}(z),\nu_q^{\otimes s}(z)\bigr)
 \ \le\ F(\mu_p^{\otimes s},\nu_q^{\otimes s})\ <\ (1-\gamma^2)^{s/2}.
\]
Define $E:=\bigcup_{p\in A}\bigcap_{q\in B}E_{p,q}\subseteq\Omega^s$. Then $\mu_p^{\otimes s}(E^c)\le\sum_{q\in B}\mu_p^{\otimes s}(E_{p,q}^c)$ for every $p\in A$, and $\nu_q^{\otimes s}(E)\le\sum_{p\in A}\nu_q^{\otimes s}(E_{p,q})$ for every $q\in B$. Therefore
\begin{align*}
 \TV(\cP^{(s)},\cQ^{(s)})\ \ge\ \cP^{(s)}(E)-\cQ^{(s)}(E)
 &\ge\ \frac{|A|-|N|}{M}-\frac1M\sum_{p\in A}\mu_p^{\otimes s}(E^c)-\frac1M\sum_{q\in B}\nu_q^{\otimes s}(E)\\
 &\ge\ \frac{|A|-|N|}{M}-\frac1M\sum_{p\in A}\sum_{q\in B}\bigl(\mu_p^{\otimes s}(E_{p,q}^c)+\nu_q^{\otimes s}(E_{p,q})\bigr)\\
 &\ge\ \frac{W-\gamma}{1-\gamma}-\frac{|A|\,|B|}{M}(1-\gamma^2)^{s/2},
\end{align*}
and $|A|\,|B|/M\le M$ completes the proof.
\end{proof}

Iterating Lemma~\ref{lem:one-step} across $k$ cuts compresses any $k$-cut distance into $0$-cut total variation distance while keeping the top-level gap at $\delta/4$ independently of $k$.

\begin{theorem}[branching-tree compression for $k$ cuts]\label{thm:kcut-tree}
Let $k\ge1$, $C=\{t_1<\cdots<t_k\}\subseteq[N-1]$ with block lengths $\ell_j=t_j-t_{j-1}$, and $\delta\in(0,1]$. Set $\delta_j:=\delta/2^{j-1}$ for $1\le j\le k$, and define $\mathbf s=(s_1,\ldots,s_k)$ by
\[
 s_j\ :=\ \Bigl\lceil\frac{128}{\delta_j^2}\bigl(\ell_j\ln 2+\ln(4/\delta_j)\bigr)\Bigr\rceil\quad(1\le j\le k-1),
 \qquad
 s_k\ :=\ \Bigl\lceil\frac{8}{\delta_k^2}\bigl(\ell_k\ln 2+\ln(4/\delta_k)\bigr)\Bigr\rceil,
\]
with $S_k=\prod_{j=1}^k s_j$. Then for all $F,G\colon\{0,1\}^N\to\{0,1\}^m$:
\begin{enumerate}
\item[(a)] $\TV\bigl(F^{(\mathbf s)},\,G^{(\mathbf s)}\bigr)\le S_k\,d_C(F,G)$.
\item[(b)] If $d_C(F,G)\ge\delta$, then $\TV\bigl(F^{(\mathbf s)},\,G^{(\mathbf s)}\bigr)\ge\delta/4$.
\item[(c)] $S_k\le 2^{k^2+6k}\bigl((N/k+k+\log_2(4/\delta))/\delta^2\bigr)^k=O_k\bigl(((N+\log(2/\delta))/\delta^2)^k\bigr)$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Induction on $k$. For $k=0$ ($S_0=1$) there is equality. For $k\ge1$, applying Lemma~\ref{lem:one-step}(a) to $\mu_p=\mathcal L((F_p)^{(\mathbf s')})$ and $\nu_q=\mathcal L((G_q)^{(\mathbf s')})$ with optimal matching $\sigma$ for $d_C(F,G)$, and then the induction hypothesis for $C'=C-t_1$, gives
\begin{align*}
 \TV\bigl(F^{(\mathbf s)},G^{(\mathbf s)}\bigr)
 &\le\ \frac{s_1}{2^{t_1}}\sum_{p\in\{0,1\}^{t_1}}\TV\bigl((F_p)^{(\mathbf s')},(G_{\sigma(p)})^{(\mathbf s')}\bigr)\\
 &\le\ \frac{s_1 S_{k-1}}{2^{t_1}}\sum_{p}d_{C'}(F_p,G_{\sigma(p)})
 \ =\ S_k\,d_C(F,G).
\end{align*}

(b) Induction on $k\ge1$. For $k=1$, Lemma~\ref{lem:one-step}(b) with $M=2^{\ell_1}$ and $\gamma=\delta/2$ gives
\[
 \TV\bigl(F^{(s_1)},G^{(s_1)}\bigr)\ \ge\ \frac\delta2-2^{\ell_1}e^{-\delta^2 s_1/8}\ \ge\ \frac\delta2-\frac\delta4\ =\ \frac\delta4.
\]
For $k\ge2$, assume $d_C(F,G)\ge\delta$ and put $M=2^{\ell_1}$, $C'=C-t_1$, and $\mathbf s'=(s_2,\ldots,s_k)$. Notice that $\mathbf s'$ is precisely the branching vector defined by the theorem for $(C',\delta/2)$ because $\delta_j=(\delta/2)/2^{(j-1)-1}$ for $2\le j\le k$. Form the bipartite graph $H_{\delta/2}$ on $\{0,1\}^{\ell_1}\times\{0,1\}^{\ell_1}$ with edge $(p,q)$ iff $d_{C'}(F_p,G_q)\le\delta/2$. By Hall's defect theorem (as in Lemma~\ref{lem:one-step}(b)), there exist $A\subseteq\{0,1\}^{\ell_1}$, $N=N_{H_{\delta/2}}(A)$, and $B=\{0,1\}^{\ell_1}\setminus N$ such that $(|A|-|N|)/M\ge\delta/2$ and $d_{C'}(F_p,G_q)>\delta/2$ for all $(p,q)\in A\times B$.

By the induction hypothesis applied to each $(F_p,G_q)$ with $(p,q)\in A\times B$, the distributions $\mu_p=\mathcal L((F_p)^{(\mathbf s')})$ and $\nu_q=\mathcal L((G_q)^{(\mathbf s')})$ satisfy $\TV(\mu_p,\nu_q)\ge(\delta/2)/4=\delta/8$. Hence $F(\mu_p^{\otimes s_1},\nu_q^{\otimes s_1})\le e^{-(\delta/8)^2 s_1/2}=e^{-\delta^2 s_1/128}$ for all $(p,q)\in A\times B$. Using the event $E=\bigcup_{p\in A}\bigcap_{q\in B}E_{p,q}$ exactly as in Lemma~\ref{lem:one-step}(b),
\[
 \TV\bigl(F^{(\mathbf s)},G^{(\mathbf s)}\bigr)\ \ge\ \frac{|A|-|N|}{M}-Me^{-\delta^2 s_1/128}\ \ge\ \frac\delta2-\frac\delta4\ =\ \frac\delta4.
\]

(c) For each $1\le j\le k$, since $\delta_j=\delta 2^{-(j-1)}$ and $\ell_j\ln 2+\ln(4/\delta_j)\le\ell_j+j+\log_2(2/\delta)$, absorbing the ceiling $+1$ into $\log_2(4/\delta)$ gives $s_j\le 2^7\cdot 4^{j-1}\delta^{-2}\bigl(\ell_j+j+\log_2(4/\delta)\bigr)$. Using $\prod_{j=1}^k 4^{j-1}=2^{k(k-1)}$ and AM--GM on $\frac1k\sum_{j=1}^k(\ell_j+j+\log_2(4/\delta))\le\frac{N}{k}+k+\log_2(4/\delta)$ yields the stated bound.
\end{proof}

\begin{theorem}[$\SZK$-completeness for constant cuts]\label{thm:kcut-szk}
Fix any integer $k\ge0$. Given circuits $F,G\colon\{0,1\}^N\to\{0,1\}^m$, a cut set $C\subseteq[N-1]$ of size $k$, and $\delta\in(0,1]$ with $\delta\ge1/\operatorname{poly}(N)$, let $S_k$ be as in Theorem~\ref{thm:kcut-tree} ($S_0=1$). Distinguishing
\[
 \text{\textsc{Yes}: }d_C(F,G)\le\frac{\delta^2}{512\,S_k}
 \qquad\text{versus}\qquad
 \text{\textsc{No}: }d_C(F,G)\ge\delta
\]
is in $\SZK$. If in addition $\delta\le1-1/\operatorname{poly}(N)$, it is $\SZK$-complete under deterministic polynomial-time many-one reductions, and $\SZK$-hardness holds even when the cut set $C$ is fixed in advance (arbitrary $|C|=k$). The restriction to Yes instances with $d_C(F,G)=0$ is in $\SZK$ for every $\delta\in(0,1]$ with $\delta\ge1/\operatorname{poly}(N)$.
\end{theorem}
\begin{proof}
\emph{Membership in $\SZK$.} For $k=0$, $d_\varnothing=\TV$; for $k\ge1$, construct $(F^{(\mathbf s)},G^{(\mathbf s)})$ deterministically in time $O(S_k(|F|+|G|))=\operatorname{poly}(|F|+|G|,N,1/\delta)$. Put $\beta'=\delta/4$ (or $\delta$ if $k=0$) and $r=\lceil 4/(\beta')^2\rceil=\operatorname{poly}(N,1/\delta)$, and form the $r$-fold direct-product circuits $\widetilde F=(F^{(\mathbf s)})^{\otimes r}$ and $\widetilde G=(G^{(\mathbf s)})^{\otimes r}$.
\begin{itemize}
\item On a \textsc{Yes}-instance, Theorem~\ref{thm:kcut-tree}(a) gives $\TV(F^{(\mathbf s)},G^{(\mathbf s)})\le\frac{\delta^2}{512}=\frac{(\beta')^2}{32}$, so
\[
 \TV(\widetilde F,\widetilde G)\ \le\ r\cdot\frac{(\beta')^2}{32}\ \le\ \left(\frac{4}{(\beta')^2}+1\right)\frac{(\beta')^2}{32}\ \le\ \frac{5}{32}\ <\ \frac13.
\]
\item On a \textsc{No}-instance, Theorem~\ref{thm:kcut-tree}(b) gives $\TV(F^{(\mathbf s)},G^{(\mathbf s)})\ge\beta'$, so by fidelity tensorization,
\[
 \TV(\widetilde F,\widetilde G)\ \ge\ 1-(1-(\beta')^2)^{r/2}\ \ge\ 1-e^{-(\beta')^2 r/2}\ \ge\ 1-e^{-2}\ >\ \frac23.
\]
\end{itemize}
Thus $(F,G,C)$ reduces in deterministic polynomial time to the complement of $\mathrm{SD}^{1/3,2/3}$ (Yes instances are close), which is $\SZK$-complete~\cite{SV03}, since $\SZK$ is closed under complement~\cite{Oka}.

\emph{Hardness for every fixed cut set $C$.} Let $(A,B)$ be an instance of $\mathrm{SD}^{2^{-n},1-2^{-n}}$ on $r$ random bits, and set $N=(k+1)r$. For any cut set $C\subseteq[N-1]$ of size $k$, by the pigeonhole principle at least one of the $k+1$ blocks $B_1,\ldots,B_{k+1}$ has length $\ell_j\ge r$. Define $F(x)=A(x_{B_j,1\ldots r})$ and $G(x)=B(x_{B_j,1\ldots r})$, depending only on the first $r$ bits of block $B_j$. Every prefix before $B_j$ leaves identical residuals, and every string $p\in\{0,1\}^{\ell_j}$ determines point masses $\delta_{A(p_{1\ldots r})}$ and $\delta_{B(p_{1\ldots r})}$ whose $(C-t_j)$-cut distance is $\mathbf 1[A(p_{1\ldots r})\ne B(q_{1\ldots r})]$. Hence $d_C(F,G)=\min_{\sigma\in S_{2^{\ell_j}}}\Pr_p[A(p_{1\ldots r})\ne B(\sigma(p)_{1\ldots r})]=\TV(A(U_r),B(U_r))$. It remains to choose $n$ with $2^{-n}\le\delta^2/(512S_k)$ and $1-2^{-n}\ge\delta$. By the polarization lemma of~\cite{SV03}, an instance $x$ of statistical difference with thresholds $1/3$ and $2/3$ and a parameter $n$ can be mapped in time $\operatorname{poly}(|x|,n)$ to a pair $(A,B)$ whose distance is at most $2^{-n}$ if the original distance is at most $1/3$ and at least $1-2^{-n}$ if it is at least $2/3$. Take $n=|x|$, so that $r$ and $N$ are polynomial in $n$. Since $\delta^2/(512S_k)\ge1/\operatorname{poly}(N)$ by Theorem~\ref{thm:kcut-tree}(c) and $1-\delta\ge1/\operatorname{poly}(N)$ by assumption, both inequalities hold for all sufficiently large $n$, which completes the reduction. The second inequality is the only place where the upper bound on $\delta$ is used; the argument gives no hardness at $\delta=1$.
\end{proof}

\subsection{The exact-zero promise $d_C(F,G)=0$ versus $d_C(F,G)\ge\delta$}\label{sec:exact-zero}

The hardness reduction in Theorem~\ref{thm:kcut-szk} produces \textsc{Yes}-instances at distance $2^{-n}$ rather than $0$, already for $k=0$. While the exact-zero problem ($d_C(F,G)=0$ vs.\ $d_C(F,G)\ge\delta$, with $\delta\ge1/\operatorname{poly}(N)$) is manifestly a restriction of Theorem~\ref{thm:kcut-szk} and therefore lies in $\SZK$, upgrading its lower bound to $\SZK$-hardness is a subtle open question already at $k=0$. We record the exact-zero hardness that perfect zero-knowledge protocols give, which at $k=0$ is due to Sahai and Vadhan~\cite[Proposition~5.5]{SV03}, and we prove an unconditional barrier against black-box reductions from $\mathrm{SD}^{2^{-n},1-2^{-n}}$ that make few oracle queries, valid when the samplers use slightly more than $n$ random bits. The example after Theorem~\ref{thm:bb-zero-barrier} shows that this condition on the number of random bits cannot be dropped.

Let $\pcHVPZK$ denote the class of promise problems admitting a public-coin honest-verifier perfect zero-knowledge interactive proof with perfect completeness (and soundness $\le1/2$). It contains Graph Isomorphism and Quadratic Residuosity (their standard three-message protocols are public-coin, perfectly complete and honest-verifier perfect zero knowledge), and every problem with a non-interactive perfect zero-knowledge proof that has perfect completeness. Since honest-verifier statistical zero knowledge equals $\SZK$, $\pcHVPZK\subseteq\SZK$.

\begin{theorem}[exact-zero hardness for $\pcHVPZK$]\label{thm:exact-zero-hard}
Fix any integer $k\ge0$ and, for each $N$, any cut set $C\subseteq[N-1]$ of size $k$. For every $\delta=\delta(N)$ with $1/\operatorname{poly}(N)\le\delta\le1-2^{-\sqrt N}$, distinguishing $d_C(F,G)=0$ from $d_C(F,G)\ge\delta$ lies in $\SZK$ and is $\pcHVPZK$-hard under deterministic polynomial-time many-one reductions. For $k=0$ the hardness is due to Sahai and Vadhan~\cite[Proposition~5.5]{SV03}.
\end{theorem}
\begin{proof}
Membership in $\SZK$ follows from the membership part of Theorem~\ref{thm:kcut-szk}, which applies because $\delta\ge1/\operatorname{poly}(N)$ and every Yes instance has $d_C(F,G)=0\le\delta^2/(512S_k)$. For hardness, let $\Pi\in\pcHVPZK$ have an $r$-round public-coin protocol $(P,V)$ with perfect completeness, soundness $\le1/2$, and polynomial-time simulator $S(x)$ outputting a transcript $(a_1,b_1,\ldots,a_r,b_r)$ (where $a_i$ is the prover's $i$-th message and $b_i\in\{0,1\}^{\ell_i}$ is the verifier's $i$-th public random string) identically distributed to $\langle P,V\rangle(x)$ whenever $x\in\Pi_{\mathrm{yes}}$.

Let $R=2^{\lceil\log_2(r+1)\rceil}<2(r+1)$. Define two sampling circuits $A,B$ that draw $i\sim U_{\log_2 R}\in\{0,1,\ldots,R-1\}$ and run $S(x)$ to obtain $(a_1,b_1,\ldots,a_r,b_r)$:
\begin{itemize}
\item If $i=0$, $A$ outputs $(0,\mathbf 1[V(x,a_1,b_1,\ldots,a_r,b_r)=1])$ and $B$ outputs $(0,1)$.
\item If $1\le i\le r$, $A$ outputs $(i,a_1,b_1,\ldots,a_i,b_i)$ and $B$ draws a fresh independent uniform $\tilde b_i\sim U_{\ell_i}$ and outputs $(i,a_1,b_1,\ldots,a_i,\tilde b_i)$.
\item If $r<i<R$, both $A$ and $B$ output $(i,\bot)$.
\end{itemize}
\emph{Completeness.} If $x\in\Pi_{\mathrm{yes}}$, then $S(x)\equiv\langle P,V\rangle(x)$ identically: $V$ accepts with probability $1$ (giving exact agreement at $i=0$), and in $\langle P,V\rangle(x)$ each verifier coin string $b_i$ is uniform on $\{0,1\}^{\ell_i}$ and independent of $(a_1,b_1,\ldots,a_i)$ (giving exact agreement at every $1\le i\le r$). Hence $\TV(A,B)=0$.

This reduction is due to Sahai and Vadhan: Proposition~5.5 of~\cite{SV03} shows that every promise problem with a public-coin perfect zero-knowledge proof with perfect completeness reduces to statistical difference with identical distributions on Yes instances and distance at least $1/2$ on No instances. Perfect zero knowledge and perfect completeness are what make the Yes distance exactly $0$. We give the argument in full because the embedding into a cut set below starts from these samplers; what is added here is that embedding, for $k\ge1$.

\emph{Soundness.} Suppose $x\in\Pi_{\mathrm{no}}$. Let $p_{\mathrm{rej}}:=\Pr[V\text{ rejects }S(x)]$, and for $1\le j\le r$ let $\eps_j:=\TV((a_1,b_1,\ldots,a_j,b_j),(a_1,b_1,\ldots,a_j,\tilde b_j))$. Define the canonical simulated prover $P^*$ that at round $j$, given prefix $h_{j-1}=(a_1,b_1,\ldots,a_{j-1},b_{j-1})$, samples $a_j$ from the conditional distribution of $S(x)$'s $j$-th prover message given $h_{j-1}$ (or outputs $0$ if $h_{j-1}$ has zero probability under $S(x)$). For $0\le j\le r$, let $H_j$ be the hybrid transcript generated by sampling the prefix $(a_1,b_1,\ldots,a_j,b_j)$ from $S(x)$ and running $(P^*,V)$ for rounds $j+1,\ldots,r$. Then $H_r\equiv S(x)$ and $H_0\equiv\langle P^*,V\rangle(x)$. Between $H_j$ and $H_{j-1}$, since $P^*$ reproduces the exact conditional law of $a_j$ given $(a_1,b_1,\ldots,a_{j-1},b_{j-1})$, both hybrids apply the same randomized continuation $(P^*,V)$ from round $j+1$ onwards to the prefix distributions $(a_1,b_1,\ldots,a_j,b_j)$ and $(a_1,b_1,\ldots,a_j,\tilde b_j)$ respectively. By data processing, $\TV(H_j,H_{j-1})\le\eps_j$, so $\TV(S(x),\langle P^*,V\rangle(x))\le\sum_{j=1}^r\eps_j$. Since soundness gives $\Pr[V\text{ accepts }\langle P^*,V\rangle(x)]\le1/2$,
\[
 \frac12\ \le\ 1-\Pr\bigl[V\text{ accepts }\langle P^*,V\rangle(x)\bigr]\ \le\ p_{\mathrm{rej}}+\sum_{j=1}^r\eps_j\ =\ R\,\TV(A,B),
\]
so $\TV(A,B)\ge 1/(2R)>1/(4(r+1))$. Let $\rho$ be the number of random bits of $A$ and of $B$ (padded to a common length), and put $n:=33(k+1)(r+1)^2\rho$, which is polynomial in $|x|$. Taking $t=\lceil 32(r+1)^2 n\rceil$ independent copies $(A^{\otimes t},B^{\otimes t})$ preserves $\TV=0$ on \textsc{Yes}-instances and amplifies \textsc{No}-instances to $\TV\ge 1-e^{-n}$. Embedding $(A^{\otimes t},B^{\otimes t})$ into the pigeonhole block $B_j$ of any fixed $k$-cut set $C\subseteq[N-1]$ with $N=(k+1)t\rho$ (as in Theorem~\ref{thm:kcut-szk}) gives $d_C(F,G)=\TV(A^{\otimes t},B^{\otimes t})$. Since $t\le33(r+1)^2n$, we have $N\le n^2$, so on \textsc{No}-instances $d_C(F,G)\ge1-e^{-n}\ge1-2^{-\sqrt N}\ge\delta$.
\end{proof}

\begin{theorem}[black-box barrier against reducing $\mathrm{SD}$ to exact-zero $d_C$]\label{thm:bb-zero-barrier}
Let $k\ge0$, $\delta\in(0,1]$ and $0<\beta<\alpha\le1$. Let $R$ be a black-box reduction that, given oracle access to $A,B\colon\{0,1\}^r\to\{0,1\}^m$, makes at most $q_{\mathrm{red}}$ adaptive oracle queries during construction and outputs oracle circuits $F^{A,B},G^{A,B}\colon\{0,1\}^N\to\{0,1\}^{m'}$ (making at most $q_{\mathrm{eval}}$ adaptive queries per evaluation) and a cut set $C\subseteq[N-1]$ of size $k$. Let $S_k$ be an upper bound on the branching-tree multiplicity of Theorem~\ref{thm:kcut-tree} for $\delta$ and every cut set that $R$ can output ($S_0=1$). Write $\mathrm{SD}^{\le\beta,\ge\alpha}$ for statistical difference with Yes instances $\TV\le\beta$ and No instances $\TV\ge\alpha$.
\begin{enumerate}
\item[(a)] \emph{Deterministic reductions.} If $R$ is deterministic and
\[
 \beta\ \ge\ \frac{S_k\,q_{\mathrm{eval}}}{2^r}
 \qquad\text{and}\qquad
 1-\alpha\ \ge\ \frac{q_{\mathrm{red}}}{2^r},
\]
then $R$ does not reduce $\mathrm{SD}^{\le\beta,\ge\alpha}$ to distinguishing $d_C(F,G)=0$ from $d_C(F,G)\ge\delta$.
\item[(b)] \emph{Randomized reductions with perfect completeness.} Let $R$ be randomized, and suppose that for every outcome of its coins it maps every pair with $\TV(A(U_r),B(U_r))\le\beta$ to an instance with $d_C(F,G)=0$. If
\[
 \beta\ \ge\ \frac{q_{\mathrm{red}}+S_k\,q_{\mathrm{eval}}}{2^r},
\]
then for every outcome of its coins $R$ maps the pair of constant oracles $A\equiv0^m$, $B\equiv10^{m-1}$, which has $\TV=1$, to an instance with $d_C(F,G)<\delta$. Hence $R$ does not reduce $\mathrm{SD}^{\le\beta,\ge\alpha}$ to distinguishing $d_C(F,G)=0$ from $d_C(F,G)\ge\delta$, whatever its soundness error below $1$ and whatever $\alpha\le1$.
\end{enumerate}
In particular, for $n\ge2$ a reduction of either kind does not map $\mathrm{SD}^{2^{-n},1-2^{-n}}$ on samplers with $r$ random bits to exact-zero $k$-cut distance whenever
\[
 r\ \ge\ n+\log_2\bigl(q_{\mathrm{red}}+S_k\,q_{\mathrm{eval}}\bigr).
\]
For constant $k$, $\delta\ge1/\operatorname{poly}(n)$ and $N,q_{\mathrm{red}},q_{\mathrm{eval}}\le\operatorname{poly}(n)$ this holds as soon as $r\ge n+c\log n$ for a suitable constant $c$, and for $k=O(\log n)$ as soon as $r\ge n+c\log^2n$. No such statement holds at $r=n$; see the example after the proof.
\end{theorem}
\begin{proof}
(a) Test $R$ on $1$-bit oracles $A\equiv 0$ and $B=f\colon\{0,1\}^r\to\{0,1\}$ (if $m>1$, pad every oracle answer with $m-1$ zeros). On the zero oracle $f\equiv 0$, $R^{0,0}$ queries a fixed set $Q_0\subseteq\{0,1\}^r$ of size $|Q_0|\le q_{\mathrm{red}}$ and outputs a fixed tuple $(F_0,G_0,C_0)$. Set $M':=2^r-|Q_0|$, and for each $c\in\{0,1,\ldots,M'\}$ let $\cD'_c$ be the uniform distribution over all Boolean functions $f\colon\{0,1\}^r\to\{0,1\}$ satisfying $f|_{Q_0}\equiv 0$ and $|f^{-1}(1)|=c$.

For every $f$ in the support of $\cD'_c$, $R^{0,f}$ receives identical answers $0$ on $Q_0$ and therefore outputs the exact same circuits and cut set $(F_0,G_0,C_0)$. Let $\mathbf s$ be the branching vector of Theorem~\ref{thm:kcut-tree} for $(C_0,\delta)$ (taking $\mathbf s=()$ if $k=0$), and put $H_F^f:=(F_0^{0,f})^{(\mathbf s)}$ and $H_G^f:=(G_0^{0,f})^{(\mathbf s)}$. Each evaluation of $H_F^f$ or $H_G^f$ makes at most $Q:=S_k\,q_{\mathrm{eval}}$ adaptive queries to $f$. For any fixed input $x$ and output string $z$, every root-to-leaf path of the depth-$\le Q$ decision tree querying $a$ ones and $b$ zeros outside $Q_0$ ($a+b=d\le Q$; paths querying a one inside $Q_0$ have probability $0$) is taken under $f\sim\cD'_c$ with probability
\[
 \frac{\binom{M'-d}{c-a}}{\binom{M'}{c}}
 \ =\ \frac{c(c-1)\cdots(c-a+1)\,(M'-c)\cdots(M'-c-b+1)}{M'(M'-1)\cdots(M'-d+1)},
\]
which is a real polynomial in $c$ of degree $d\le Q$ on all of $\{0,1,\ldots,M'\}$. Averaging over all inputs of $H_F^f$ and $H_G^f$, the expected difference
\[
 P_z(c)\ :=\ \E_{f\sim\cD'_c}\Bigl[\Pr\bigl[H_F^f=z\bigr]-\Pr\bigl[H_G^f=z\bigr]\Bigr]
\]
is a polynomial in $c$ of degree at most $Q$ for every output string $z$.

Note that $\lfloor\beta 2^r\rfloor<\alpha2^r\le2^r-q_{\mathrm{red}}\le M'$. For every integer $c\in\{0,1,\ldots,\lfloor\beta 2^r\rfloor\}$, every $f\in\operatorname{supp}(\cD'_c)$ satisfies $\TV(0,f)=c/2^r\le\beta$, so $R$'s completeness forces $d_{C_0}(F_0^{0,f},G_0^{0,f})=0$, whence Theorem~\ref{thm:kcut-tree}(a) gives $\TV(H_F^f,H_G^f)=0$ and therefore $P_z(c)=0$. Because $\lfloor\beta 2^r\rfloor\ge Q$, the degree-$\le Q$ polynomial $P_z$ has at least $Q+1$ distinct roots and thus vanishes identically on $\{0,1,\ldots,M'\}$. Evaluating at $c=M'$, where $\cD'_{M'}$ is the single point mass on $f^*=\mathbf 1_{\{0,1\}^r\setminus Q_0}$, gives $\Pr[H_F^{f^*}=z]=\Pr[H_G^{f^*}=z]$ for every $z$, i.e.\ $\TV(H_F^{f^*},H_G^{f^*})=0$. Yet $\TV(0,f^*)=M'/2^r=1-|Q_0|/2^r\ge\alpha$, so $R$'s soundness requires $d_{C_0}(F_0^{0,f^*},G_0^{0,f^*})\ge\delta$, which by Theorem~\ref{thm:kcut-tree}(b) implies $\TV(H_F^{f^*},H_G^{f^*})\ge\delta/4>0$, a contradiction. The No instance $f^*$ depends on $R$ through $Q_0$. For a randomized reduction it would depend on the coins, which is why part (b) argues differently.

(b) Fix an outcome of the coins of $R$; then $R$ is a deterministic decision tree of depth at most $q_{\mathrm{red}}$ in the oracle answers. Again take $A\equiv0$ and $B=f$, and for $c\in\{0,1,\ldots,2^r\}$ let $\cD_c$ be the uniform distribution over all $f\colon\{0,1\}^r\to\{0,1\}$ with $|f^{-1}(1)|=c$. Let $\tau_1$ be the root-to-leaf path of $R$ along which every query to $B$ is answered $1$, let $T_1$ be the set of points queried along it, so that $|T_1|\le q_{\mathrm{red}}$, and let $(F_1,G_1,C_1)$ be the output at its leaf. Thus $R^{0,f}$ follows $\tau_1$ and outputs $(F_1,G_1,C_1)$ whenever $f\equiv1$ on $T_1$, in particular for $f\equiv1$. Let $\mathbf s$ be the branching vector of Theorem~\ref{thm:kcut-tree} for $(C_1,\delta)$ (taking $\mathbf s=()$ if $k=0$), and put $H_F^f:=(F_1^{0,f})^{(\mathbf s)}$ and $H_G^f:=(G_1^{0,f})^{(\mathbf s)}$; each evaluation makes at most $Q:=S_k\,q_{\mathrm{eval}}$ adaptive queries to $f$. For every output string $z$ define
\[
 P_z(c)\ :=\ \E_{f\sim\cD_c}\Bigl[\mathbf 1\bigl[f|_{T_1}\equiv1\bigr]\cdot\Bigl(\Pr\bigl[H_F^f=z\bigr]-\Pr\bigl[H_G^f=z\bigr]\Bigr)\Bigr].
\]
Fix an input of $H_F^f$ or $H_G^f$ and a root-to-leaf path of its decision tree. The event that $f\equiv1$ on $T_1$ and that this path is followed either is impossible or fixes $f$ on a set of $d\le q_{\mathrm{red}}+Q$ points, $a$ of them to $1$ and $b=d-a$ to $0$. Its probability under $\cD_c$ is $\binom{2^r-d}{c-a}/\binom{2^r}{c}$, which by the identity displayed in part (a), with $2^r$ in place of $M'$, is a polynomial in $c$ of degree $d$ on $\{0,1,\ldots,2^r\}$. Hence $P_z$ is a polynomial in $c$ of degree at most $q_{\mathrm{red}}+Q$.

For every integer $c\le\lfloor\beta2^r\rfloor$, every $f$ in the support of $\cD_c$ has $\TV(0,f)=c/2^r\le\beta$. If moreover $f\equiv1$ on $T_1$, perfect completeness gives $d_{C_1}(F_1^{0,f},G_1^{0,f})=0$, and Theorem~\ref{thm:kcut-tree}(a) gives $\TV(H_F^f,H_G^f)=0$. So $P_z(c)=0$ for $c=0,1,\ldots,\lfloor\beta2^r\rfloor$. Since $\lfloor\beta2^r\rfloor\ge q_{\mathrm{red}}+Q$, the polynomial $P_z$ has more roots than its degree and vanishes identically. At $c=2^r$ the distribution $\cD_c$ is the point mass on $f\equiv1$, so $\Pr[H_F^{1}=z]=\Pr[H_G^{1}=z]$ for every $z$, that is, $\TV(H_F^{1},H_G^{1})=0$. By Theorem~\ref{thm:kcut-tree}(b), $d_{C_1}(F_1^{0,1},G_1^{0,1})<\delta$. The pair $(0,1)$ does not depend on the coins and has $\TV=1\ge\alpha$, so $R$ maps this No instance outside the No set with probability $1$.

For the last assertion of the theorem take $\beta=2^{-n}$ and $\alpha=1-2^{-n}$: the displayed condition on $r$ says $\beta2^r\ge q_{\mathrm{red}}+S_k\,q_{\mathrm{eval}}$, which implies the hypotheses of (a) and of (b), and $S_k$ is polynomial in $n$ for constant $k$ and $2^{O(\log^2n)}$ for $k=O(\log n)$ by Theorem~\ref{thm:kcut-tree}(c).
\end{proof}

\paragraph{The case $r=n$.} The conditions in Theorem~\ref{thm:bb-zero-barrier} compare $\beta2^r$ with the number of oracle queries, and they cannot be dropped: for samplers on exactly $r=n$ random bits there is a deterministic black-box reduction from $\mathrm{SD}^{2^{-n},1-2^{-n}}$ to the exact-zero problem at $k=0$ with $q_{\mathrm{red}}=0$ and $q_{\mathrm{eval}}=3$. This was pointed out to us by a reviewer for the Hexagon preprint server; we give a variant of the reviewer's construction. Let $P$ and $Q$ be the output laws of $A$ and $B$, put $M=2^n$ and $v=P-Q$, so that every entry of $v$ is a multiple of $1/M$. The circuit $F$ first flips a fair coin. On heads it chooses one of the patterns $PPP$, $PQQ$, $QPQ$, $QQP$ uniformly, draws three independent samples $(x_1,x_2,x_3)$ from the laws named by the pattern, and outputs the triple if its entries are distinct and otherwise the value that occurs at least twice. On tails it outputs one sample of $P$ with probability $1/(2M^2)$, decided by $2n+1$ further fair bits, and a fixed symbol $\bot$ otherwise. The circuit $G$ is the same with the patterns $QQQ$, $QPP$, $PQP$, $PPQ$ on heads and a sample of $Q$ on tails. Triples, single values and $\bot$ are encoded as distinct outputs. The eight patterns are the terms of $(P-Q)^{\otimes3}$, those of $F$ with sign $+$ and those of $G$ with sign $-$. So the two output laws differ by $\frac18v_iv_jv_k$ at each triple $(i,j,k)$ of distinct values and, because $\sum_{j\ne i}v_j=-v_i$, by $\frac18(v_i^3-3v_i^3)+\frac14v_i/M^2=-\frac14(v_i^3-v_i/M^2)$ at each single value $i$. Hence
\[
 \TV(F,G)\ =\ \frac1{16}\Bigl(\sum_{i,j,k\ \mathrm{distinct}}|v_iv_jv_k|+2\sum_i\bigl|v_i^3-v_i/M^2\bigr|\Bigr),
\]
where the first sum is over ordered triples. If $\TV(P,Q)\le2^{-n}=1/M$, then $v=0$ or $v$ has exactly two nonzero entries, $1/M$ and $-1/M$; every term vanishes and $\TV(F,G)=0$. In general let $h=\TV(P,Q)$, $a_i=|v_i|$ and $p_j=\sum_ia_i^j$, so that $p_1=2h$. Expanding $p_1^3$ gives $\sum_{\mathrm{distinct}}a_ia_ja_k=p_1^3-3p_1p_2+2p_3$. The positive entries of $v$ sum to $h$, and expanding the cube of this sum shows that their power sums satisfy $3hp_2^+-2p_3^+\le h^3$; the same holds for the negative entries. Therefore $3p_1p_2-4p_3\le4h^3$ and
\[
 \TV(F,G)\ \ge\ \frac1{16}\bigl(p_1^3-3p_1p_2+4p_3-2p_1/M^2\bigr)\ \ge\ \frac{h^3-h/M^2}{4},
\]
which is at least $\frac3{32}$ when $h\ge1-2^{-n}$ and $n\ge2$. So $(A,B)\mapsto(F,G)$ reduces $\mathrm{SD}^{2^{-n},1-2^{-n}}$ on samplers with $n$ random bits to distinguishing $d_\varnothing(F,G)=0$ from $d_\varnothing(F,G)\ge\frac3{32}$. This does not contradict Theorem~\ref{thm:bb-zero-barrier}, because here $\beta2^r=1<q_{\mathrm{eval}}$.

\begin{corollary}[barriers and quasi-polynomial regime]\label{cor:kcut-barriers}
\begin{enumerate}
\item[(a)] For any fixed $k\ge0$, the promise problem of Theorem~\ref{thm:kcut-szk}, and its restriction to Yes threshold $0$, is not $\NP$-hard (nor $\PS$-hard) under polynomial-time many-one reductions unless $\PH=\Sigma_2\Ptime$.
\item[(b)] For $k=O(\log N)$ cuts and constant $\delta>0$, distinguishing $d_C(F,G)=0$ from $d_C(F,G)\ge\delta$ reduces in deterministic time $N^{O(\log N)}$ to $\mathrm{SD}^{1/3,2/3}$ on circuits of size $N^{O(\log N)}$. Running the protocol of~\cite{SV03} on that instance gives a statistical zero-knowledge proof whose verifier and simulator run in time $N^{O(\log N)}$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) $\SZK\subseteq\AM\cap\coAM$~\cite{SV03}. A many-one reduction from $\mathrm{SAT}$ maps every formula to an instance inside the promise, so it would give $\NP\subseteq\coAM$, which collapses $\PH$ to $\Sigma_2\Ptime$~\cite{BHZ}. (b) In Theorem~\ref{thm:kcut-tree}(c), $S_k=2^{O(k^2+k\log N)}=2^{O(\log^2 N)}$ when $k=O(\log N)$ and $\delta=\Omega(1)$.
\end{proof}

\section{Simultaneous tightness and the two-sided sampling barrier}\label{sec:ingster}

We now prove that the branching multiplicity $s=O((t+\log(1/\delta))/\delta^2)$ in Lemma~\ref{lem:one-step} and Theorem~\ref{thm:kcut-tree} cannot be lowered below $c\,t/\delta^2$ when $\delta\le1/2$ (for pairs at distance at least $(1-\xi)\delta$, with any fixed $\xi\in(0,1)$), which matches it up to a constant factor when $t\ge C\log(1/\delta)$, and that no parallel-sample transformation $F\mapsto F^{(s)}$ can resolve the two-sided constant-gap problem $d_{\{t\}}\le\eps$ versus $d_{\{t\}}\ge1-\eps$.

\begin{theorem}[lower bound on the multiplicity]\label{thm:ingster-tight}
Let $t\ge1$, $\delta\in(0,1/2]$, $\eta\in(0,1/2)$, and $\xi\in(0,1)$. For every integer $s\ge1$ satisfying
\[
 s\ \le\ \frac{t\ln 2-\ln(32/\eta^2)}{4\delta^2},
\]
there exist two families of $M=2^t$ probability distributions $\{\mu_p\}_{p\in\{0,1\}^t}$ and $\{\nu_q\}_{q\in\{0,1\}^t}$ on an alphabet of size $2L=O\bigl(t\xi^{-2}+\delta^4 s^2\eta^{-2}\bigr)$ such that
\[
 W_{1,\TV}\bigl(\{\mu_p\},\{\nu_q\}\bigr)\ \ge\ (1-\xi)\delta
 \qquad\text{and}\qquad
 \TV\bigl(\cP^{(s)},\cQ^{(s)}\bigr)\ \le\ \eta.
\]
\end{theorem}
\begin{proof}
Choose an integer $L\ge\max\bigl(\frac{2}{\xi^2}(2t\ln 2+\ln 4),\;\frac{512\,\delta^4 s^2}{\eta^2}\bigr)$, and index the alphabet $[2L]$ as $[L]\times\{+1,-1\}$. Draw independent uniform sign vectors $\eps_p,\eps'_q\in\{+1,-1\}^L$ for $p,q\in[M]$, and define the paired-Rademacher distributions
\[
 \mu_p(j,\tau)\ :=\ \frac{1+2\delta\tau\eps_{p,j}}{2L},
 \qquad
 \nu_q(j,\tau)\ :=\ \frac{1+2\delta\tau\eps'_{q,j}}{2L}
 \qquad\bigl((j,\tau)\in[L]\times\{+1,-1\}\bigr).
\]
Since $\delta\le1/2$, every $\mu_p,\nu_q$ is a valid probability distribution. For each $(p,q)$, pair $j$ contributes $\frac{2\delta}{L}\mathbf 1[\eps_{p,j}\ne\eps'_{q,j}]$ to $\TV(\mu_p,\nu_q)$, so $\TV(\mu_p,\nu_q)=\frac{2\delta}{L}d_H(\eps_p,\eps'_q)$, where $d_H(\eps_p,\eps'_q)\sim\mathrm{Bin}(L,1/2)$. By Hoeffding's inequality and a union bound over $[M]^2$,
\[
 \Pr\bigl[\exists(p,q):\TV(\mu_p,\nu_q)<(1-\xi)\delta\bigr]\ \le\ 2^{2t}e^{-\xi^2 L/2}\ \le\ \frac14.
\]

Next compute $\E_\eps[\chi^2(\cP^{(s)}\|U)]$ where $U$ is uniform on $([L]\times\{+1,-1\})^s$. Swapping expectations over $\eps$ and $z=(z_1,\ldots,z_s)\sim U$, the coordinates $z_r=(j_r,\tau_r)$ are i.i.d.\ uniform, and for fixed $(\eps_p,\eps_{p'})$,
\[
 \E_{(j_1,\tau_1)}\bigl[(1+2\delta\tau_1\eps_{p,j_1})(1+2\delta\tau_1\eps_{p',j_1})\bigr]
 \ =\ 1+\frac{4\delta^2}{L}\langle\eps_p,\eps_{p'}\rangle
\]
because $\E[\tau_1\mid j_1]=0$ and $\tau_1^2=1$. Hence
\[
 \E_\eps\bigl[\chi^2(\cP^{(s)}\|U)\bigr]
 \ =\ \frac{1}{M^2}\sum_{p,p'=1}^M\E_\eps\left[\left(1+\frac{4\delta^2}{L}\langle\eps_p,\eps_{p'}\rangle\right)^{\!s}\right]-1.
\]
The $M$ diagonal terms ($p=p'$) contribute $\frac1M(1+4\delta^2)^s\le 2^{-t}e^{4\delta^2 s}\le\eta^2/32$. For each off-diagonal pair ($p\ne p'$), $\langle\eps_p,\eps_{p'}\rangle=\sum_{j=1}^L\zeta_j$ is a sum of i.i.d.\ Rademacher variables, so using $1+u\le e^u$ and $\cosh u\le e^{u^2/2}$,
\[
 \E\left[\left(1+\frac{4\delta^2}{L}\sum_{j=1}^L\zeta_j\right)^{\!s}\right]
 \ \le\ \left(\cosh\frac{4\delta^2 s}{L}\right)^{\!L}
 \ \le\ \exp\!\left(\frac{8\delta^4 s^2}{L}\right).
\]
Since $8\delta^4 s^2/L\le\eta^2/64<1/2$ and $e^u-1\le 2u$ on $[0,1/2]$, the off-diagonal terms exceed $1$ by at most $\eta^2/32$. Thus $\E_\eps[\chi^2(\cP^{(s)}\|U)]\le\eta^2/16$, and Cauchy--Schwarz gives
\[
 \E_\eps\bigl[\TV(\cP^{(s)},U)\bigr]\ \le\ \frac12\sqrt{\E_\eps[\chi^2(\cP^{(s)}\|U)]}\ \le\ \frac\eta8.
\]
By Markov's inequality, $\Pr[\TV(\cP^{(s)},U)>\eta/2]\le1/4$, and likewise $\Pr[\TV(\cQ^{(s)},U)>\eta/2]\le1/4$. A union bound over the three bad events ($3/4<1$) yields deterministic families with $W_{1,\TV}\ge(1-\xi)\delta$ and $\TV(\cP^{(s)},\cQ^{(s)})\le\TV(\cP^{(s)},U)+\TV(\cQ^{(s)},U)\le\eta$.
\end{proof}

\begin{theorem}[impossibility of two-sided constant-gap parallel sampling]\label{thm:twosided-barrier}
Fix any $\eps\in(0,1/4]$ and $\eta\in(0,1/2)$, and let $D=\lceil4/\eps\rceil\ge16$. For all sufficiently large $t\ge t_0(\eps,\eta)$ and \emph{every} integer $s\ge1$, at least one of the following holds (on an alphabet of size $\operatorname{poly}_{\eps,\eta}(t,s)$):
\begin{enumerate}
\item[(a)] If $s\le\frac{t\ln 2}{2\ln D}$, there are $2^t$-prefix families $(F_{\mathrm{no}},G_{\mathrm{no}})$ with
 \[d_{\{t\}}(F_{\mathrm{no}},G_{\mathrm{no}})\ge1-\eps\quad\text{and}\quad\TV(F_{\mathrm{no}}^{(s)},G_{\mathrm{no}}^{(s)})\le\eta.\]
\item[(b)] If $s>\frac{t\ln 2}{2\ln D}$, there are $2^t$-prefix families $(F_{\mathrm{yes}},G_{\mathrm{yes}})$ with
 \[d_{\{t\}}(F_{\mathrm{yes}},G_{\mathrm{yes}})\le\eps\quad\text{and}\quad\TV(F_{\mathrm{yes}}^{(s)},G_{\mathrm{yes}}^{(s)})\ge1-\eta.\]
\end{enumerate}
\end{theorem}
\begin{proof}
Work on the alphabet $[L]\times[D]$. For a vector $a\in[D]^L$, define the $D$-ary block distribution $\mu(a)$ supported on $S(a)=\{(j,a_j):j\in[L]\}$ uniformly with mass $1/L$ on each point. Then $\TV(\mu(a),\mu(b))=\frac1L\sum_{j=1}^L\mathbf 1[a_j\ne b_j]$.

\emph{Case (a): $s\le\frac{t\ln 2}{2\ln D}$.} Assume $t\ge2\log_2(32/\eta^2)$, put $M=2^t$, and choose $L\ge\max\bigl(\frac{8}{9\eps^2}(2t\ln 2+\ln 4),\;\frac{64 s^2 D}{\eta^2}\bigr)$. Draw $a_p,b_q\in[D]^L$ i.i.d.\ uniform. Since $\E[\TV(\mu(a_p),\mu(b_q))]=1-1/D\ge1-\eps/4$, Hoeffding gives $\Pr[\exists(p,q):\TV<1-\eps]\le2^{2t}e^{-\frac98\eps^2 L}\le1/4$. For the $\chi^2$-divergence against uniform $U$ on $([L]\times[D])^s$,
\[
 \E\bigl[\chi^2(\cP^{(s)}\|U)\bigr]
 \ =\ \frac{1}{M^2}\sum_{p,p'=1}^M\E\left[\left(\frac{D}{L}\sum_{j=1}^L\mathbf 1[a_{p,j}=a_{p',j}]\right)^{\!s}\right]-1.
\]
The diagonal ($p=p'$) gives $D^s/M\le 2^{-t/2}\le\eta^2/32$. For $p\ne p'$, writing $Y_j=D\mathbf 1[a_{p,j}=a_{p',j}]-1$ and using $1+u\le e^u$ together with $e^u\le 1+u+u^2$ on $[-1,1]$ (valid since $sD/L\le\eta^2/(64s)\le1$),
\begin{align*}
 \E\left[\left(1+\frac1L\sum_{j=1}^L Y_j\right)^{\!s}\right]
 &\le\ \left(\frac1D e^{s(D-1)/L}+\Bigl(1-\frac1D\Bigr)e^{-s/L}\right)^{\!L}\\
 &\le\ \left(1+\frac{s^2(D-1)}{L^2}\right)^{\!L}
 \ \le\ \exp\!\left(\frac{s^2 D}{L}\right).
\end{align*}
Since $s^2 D/L\le\eta^2/64$, this exceeds $1$ by at most $\eta^2/32$, so $\E[\chi^2]\le\eta^2/16$. Markov and the union bound as in Theorem~\ref{thm:ingster-tight} produce $(F_{\mathrm{no}},G_{\mathrm{no}})$ with $d_{\{t\}}\ge1-\eps$ and $\TV(F_{\mathrm{no}}^{(s)},G_{\mathrm{no}}^{(s)})\le\eta$.

\emph{Case (b): $s>\frac{t\ln 2}{2\ln D}$.} Put $t'=\lfloor t/4\rfloor$, $M'=2^{t'}$, and $L=\lceil\frac{D^2}{2}(2t'\ln 2+\ln 4)\rceil$. Draw $a_p,b_p\in[D]^L$ i.i.d.\ uniform for $p\in[M']$. For any independent pair $(u,v)$, $\Pr[\mu(u)(S(v))>2/D]\le e^{-2L/D^2}$. Union bounding over all $(p,p')$ with $p\ne p'$ for $(a_p,a_{p'})$ and all $(p,p')$ for $(b_p,a_{p'})$ (at most $2(M')^2$ pairs, total probability $\le 2(M')^2 e^{-2L/D^2}\le1/2$) gives deterministic $a_p,b_p$ with $\mu(a_p)(S(a_{p'}))\le2/D$ for $p\ne p'$ and $\mu(b_p)(S(a_{p'}))\le2/D$ for all $p,p'$.

Define $\mu_p=\mu(a_p)$ and $\nu_p=(1-\eps)\mu(a_p)+\eps\mu(b_p)$ for $p\in[M']$, and pad both to $2^t$ prefixes by ignoring the last $t-t'$ prefix bits. Then $d_{\{t\}}(F_{\mathrm{yes}},G_{\mathrm{yes}})\le\frac1{M'}\sum_p\TV(\mu_p,\nu_p)\le\eps$. Put $E_F=\bigcup_{p=1}^{M'}S(a_p)^s$. Clearly $F_{\mathrm{yes}}^{(s)}(E_F)=1$. For every $p\in[M']$, we have $\nu_p(S(a_p))\le(1-\eps)+\frac{2\eps}{D}\le1-\frac78\eps$ (since $D\ge16$) and $\nu_p(S(a_{p'}))\le\frac2D\le D^{-3/4}$ for $p'\ne p$ (since $D\ge16\implies 2\le D^{1/4}$). Because $s>\frac{t\ln 2}{2\ln D}$ implies $D^s>2^{t/2}$, a union bound gives
\[
 G_{\mathrm{yes}}^{(s)}(E_F)\ \le\ \Bigl(1-\frac78\eps\Bigr)^s+M' D^{-3s/4}
 \ <\ \exp\!\left(-\frac{7\eps t\ln 2}{16\ln D}\right)+2^{t/4-3t/8}
 \ \le\ \eta
\]
for $t\ge\max\bigl(8\log_2(2/\eta),\,\frac{16\ln D}{7\eps\ln 2}\ln(2/\eta)\bigr)$, so $\TV(F_{\mathrm{yes}}^{(s)},G_{\mathrm{yes}}^{(s)})\ge1-\eta$.
\end{proof}

\begin{remark}[succinct circuit realizations]
Theorems~\ref{thm:ingster-tight} and~\ref{thm:twosided-barrier} are statements about families of distributions indexed by $2^t$ prefixes; they bound what the sampler $F^{(s)}$ can do, not the complexity of the gap problems. To realize the families by small circuits one would replace the independent tables by limited-independence hash functions. The $\chi^2$ computations touch at most two prefixes and $2s$ coordinates, so $2s$-wise independence preserves them exactly; the concentration step over all $2^{2t}$ pairs of prefixes would need a moment bound in place of Hoeffding's inequality. We have not written that version out.
\end{remark}

\subsection{The two-sided constant-gap regime: $\AM$-hardness and $O(\log N)$-bit $\NP$-hardness}\label{sec:twosided-hard}

Theorem~\ref{thm:twosided-barrier} showed that no parallel-sample reduction $F^{(s)}$ maps two-sided constant-gap $1$-cut distance to statistical difference. We now show that there is a genuine complexity-theoretic jump: at $k=1$ cut, relaxing the \textsc{Yes}-threshold from $O(\delta^4/N)$ to any fixed constant $\gamma\in(0,1/2)$ pushes the problem out of $\SZK$ and $\coAM$ (unless $\PH=\Sigma_2\Ptime$) and makes it $\AM$-hard---and already $\NP$-hard at logarithmic output length $m=O(\log N)$.

\begin{lemma}[exact $1$-cut additive-share 3-XOR identity]\label{lem:3xor-1cut}
Let $a\ge0$, $b\ge1$, $M\ge1$, $r\ge1$, and $\eta\in(0,1]$. Suppose $\{\phi_z\}_{z\in\{0,1\}^a}$ is a family of 3-XOR systems on $b$ variables with $M$ clauses each, where the $j$-th clause of $\phi_z$ ($j\in\{0,\ldots,M-1\}$) is $(i_1(z,j),i_2(z,j),i_3(z,j),c(z,j))\in[b]^3\times\{0,1\}$ computable by a circuit of size $S_\phi$. Let $\ell:=\lceil\log_2(4M/\eta)\rceil$ and define the weighted clause satisfaction fraction $\tilde v_z(w):=\Pr_{u\sim U_\ell}[w_{i_1(z,u\bmod M)}\oplus w_{i_2(z,u\bmod M)}\oplus w_{i_3(z,u\bmod M)}=c(z,u\bmod M)]$, with $\widetilde{\operatorname{val}}(\phi_z):=\max_{w\in\{0,1\}^b}\tilde v_z(w)$. Put $t:=\max(a+b,r\ell)$ and $N:=2t$ (so $t=N/2$). There exist explicit circuits $F,G\colon\{0,1\}^N\to\{0,1\}^{a+r\ell+r}$ of size $O(r(S_\phi+b+\ell))$ such that
\[
 d_{\{t\}}(F,G)\ =\ 1-\E_{z\sim U_a}\!\left[\widetilde{\operatorname{val}}(\phi_z)^r\right],
 \qquad\text{with}\qquad
 \bigl|\widetilde{\operatorname{val}}(\phi_z)-\operatorname{val}(\phi_z)\bigr|\ \le\ \frac\eta4\quad\text{for all }z\in\{0,1\}^a.
\]
\end{lemma}
\begin{proof}
For each $u\in\{0,1\}^\ell$, set $j(u):=u\bmod M\in\{0,\ldots,M-1\}$. Because each residue $j\in\{0,\ldots,M-1\}$ occurs either $\lfloor 2^\ell/M\rfloor$ or $\lceil 2^\ell/M\rceil$ times among $u\in\{0,1\}^\ell$, its weight differs from $1/M$ by at most $2^{-\ell}$, so $|\tilde v_z(w)-v_z(w)|\le M\cdot 2^{-\ell}\le\eta/4$ uniformly for all $(z,w)$.

Partition the prefix $p\in\{0,1\}^t$ as $(z_L,w_L,\mathrm{pad}_L)$ with $z_L\in\{0,1\}^a$, $w_L\in\{0,1\}^b$, and $t-a-b$ unused padding bits (and similarly $q=(z_R,w_R,\mathrm{pad}_R)$), and partition the suffix $y\in\{0,1\}^t$ as $(u_1,\ldots,u_r,\mathrm{pad}')$ with $u_s\in\{0,1\}^\ell$ and $t-r\ell$ unused padding bits. For a bit string $w\in\{0,1\}^b$ write $\chi_w(z,j):=w_{i_1(z,j)}\oplus w_{i_2(z,j)}\oplus w_{i_3(z,j)}$. Define
\begin{align*}
 F(z_L,w_L,\mathrm{pad}_L;\,u_1,\ldots,u_r,\mathrm{pad}')
 &:=\ \Bigl(z_L,\;u_1,\ldots,u_r,\;\bigl(\chi_{w_L}(z_L,j(u_s))\oplus c(z_L,j(u_s))\bigr)_{s=1}^r\Bigr),\\
 G(z_R,w_R,\mathrm{pad}_R;\,u_1,\ldots,u_r,\mathrm{pad}')
 &:=\ \Bigl(z_R,\;u_1,\ldots,u_r,\;\bigl(\chi_{w_R}(z_R,j(u_s))\bigr)_{s=1}^r\Bigr).
\end{align*}
Fix any two prefixes $p=(z_L,w_L,\mathrm{pad}_L)$ and $q=(z_R,w_R,\mathrm{pad}_R)$.
\begin{itemize}
\item If $z_L\ne z_R$, the first $a$ output bits of $F_p$ and $G_q$ are disjoint constants $z_L\ne z_R$, so $\TV(F_p,G_q)=1$.
\item If $z_L=z_R=z$, then for each tuple $(u_1,\ldots,u_r)\in(\{0,1\}^\ell)^r$ (each occurring with probability $2^{-r\ell}$), $F_p$ and $G_q$ produce equal $r$-bit parity vectors if and only if $w:=w_L\oplus w_R$ satisfies all $r$ clauses $j(u_1),\ldots,j(u_r)$ of $\phi_z$. Hence
\[
 \TV(F_p,G_q)\ =\ \Pr_{u_1,\ldots,u_r\sim U_\ell}\bigl[\text{some clause }j(u_s)\text{ fails on }w_L\oplus w_R\bigr]\ =\ 1-\tilde v_z(w_L\oplus w_R)^r.
\]
\end{itemize}
For every bijection $\sigma\in S_{\{0,1\}^t}$, every term $\TV(F_p,G_{\sigma(p)})$ is therefore at least $1-\widetilde{\operatorname{val}}(\phi_{z_L})^r$ (trivially so when $z_L\ne z_R$, where it equals $1$), giving $d_{\{t\}}(F,G)\ge 1-\E_{z\sim U_a}[\widetilde{\operatorname{val}}(\phi_z)^r]$. Conversely, for each $z\in\{0,1\}^a$ choose $w^*(z)\in\{0,1\}^b$ attaining $\tilde v_z(w^*(z))=\widetilde{\operatorname{val}}(\phi_z)$, and define the bijection $\sigma^*(z,w_L,\mathrm{pad}_L):=(z,\,w_L\oplus w^*(z),\,\mathrm{pad}_L)\in S_{\{0,1\}^t}$. This bijection achieves $\E_p[\TV(F_p,G_{\sigma^*(p)})]=1-\E_{z\sim U_a}[\widetilde{\operatorname{val}}(\phi_z)^r]$, proving equality.
\end{proof}

\begin{theorem}[$\AM$-hardness and $O(\log N)$-bit $\NP$-hardness of two-sided constant-gap $1$-cut distance]\label{thm:twosided-am-hard}
Fix any constant $\gamma\in(0,1/2)$ (in particular $\gamma=1/3$, i.e.\ $d_{\{t\}}\le1/3$ versus $d_{\{t\}}\ge2/3$) and let $t=\lfloor N/2\rfloor$.
\begin{enumerate}
\item[(a)] \emph{($\NP$-hardness at logarithmic output length)} Distinguishing $d_{\{t\}}(F,G)\le\gamma$ from $d_{\{t\}}(F,G)\ge1-\gamma$ is $\NP$-hard under deterministic polynomial-time reductions even for circuits with output length $m=O_\gamma(\log N)$.
\item[(b)] \emph{($\AM$-hardness at polynomial output length)} Distinguishing $d_{\{t\}}(F,G)\le\gamma$ from $d_{\{t\}}(F,G)\ge1-\gamma$ is $\AM$-hard under deterministic polynomial-time reductions for circuits with output length $m=\operatorname{poly}(N)$.
\item[(c)] \emph{(Sharp phase transition at $k=1$)} Unless $\PH=\Sigma_2\Ptime$, distinguishing $d_{\{t\}}(F,G)\le\gamma$ from $d_{\{t\}}(F,G)\ge1-\gamma$ lies in neither $\SZK$ nor $\coAM$ (even at $m=O_\gamma(\log N)$).
\end{enumerate}
\end{theorem}
\begin{proof}
Set $r:=\lceil\log_{8/5}(4/\gamma)\rceil=O_\gamma(1)$, $\eps_H:=\min(\frac{\gamma}{8r},\frac{1}{16})$, and $\eta:=4\eps_H$. By H\aa stad's optimal inapproximability theorem for 3-LIN~\cite{Has01}, there is a deterministic polynomial-time reduction $\mathcal R$ mapping any Boolean circuit $C(w)$ to a 3-XOR system $\phi_C$ on $b=\operatorname{poly}(|C|)$ variables and $M=\operatorname{poly}(|C|)$ clauses such that $\operatorname{val}(\phi_C)\ge1-\eps_H$ if $C$ is satisfiable and $\operatorname{val}(\phi_C)\le\frac12+\eps_H$ if $C$ is unsatisfiable.

For (a), start from Circuit-SAT on $C(w)$ and apply Lemma~\ref{lem:3xor-1cut} with $a=0$ to the single 3-XOR system $\phi=\mathcal R(C)$ (note $b\ge r\ell$ after padding $b$ if needed, so $t=b$, $N=2b$, and the output length is $m=r\ell+r=O_\gamma(\log N)$). Since $|\widetilde{\operatorname{val}}(\phi)-\operatorname{val}(\phi)|\le\eta/4=\eps_H$:
\begin{itemize}
\item If $C$ is satisfiable, $\widetilde{\operatorname{val}}(\phi)\ge1-2\eps_H$, so $d_{\{t\}}(F,G)=1-\widetilde{\operatorname{val}}(\phi)^r\le 2r\eps_H\le\gamma/4<\gamma$.
\item If $C$ is unsatisfiable, $\widetilde{\operatorname{val}}(\phi)\le\frac12+2\eps_H\le\frac58$, so $d_{\{t\}}(F,G)=1-\widetilde{\operatorname{val}}(\phi)^r\ge 1-(\frac58)^r\ge1-\gamma/4>1-\gamma$.
\end{itemize}

For (b), let $\Pi\in\AM$ have an amplified two-message Arthur--Merlin protocol~\cite{BM88} with deterministic verifier circuit $V(x,z,w)$ ($z\in\{0,1\}^a$, $w\in\{0,1\}^{b_0}$) satisfying $\Pr_{z\sim U_a}[\exists w\,V(x,z,w)=1]\ge1-\gamma/4$ on $x\in\Pi_{\mathrm{yes}}$ and $\le\gamma/4$ on $x\in\Pi_{\mathrm{no}}$~\cite{BM88}. Because $\mathcal R$ runs in deterministic polynomial time, for fixed $x$ the map $(z,j)\mapsto(\text{clause }j\text{ of }\mathcal R(V(x,z,\cdot)))$ is computed by a polynomial-size Boolean circuit constructed in polynomial time from $(x,V)$. Applying Lemma~\ref{lem:3xor-1cut} to $\{\phi_z=\mathcal R(V(x,z,\cdot))\}_{z\in\{0,1\}^a}$ gives circuits $(F,G)$ with:
\begin{itemize}
\item On $x\in\Pi_{\mathrm{yes}}$: at least a $1-\gamma/4$ fraction of $z\in\{0,1\}^a$ have $\widetilde{\operatorname{val}}(\phi_z)^r\ge 1-2r\eps_H\ge1-\gamma/4$, so $d_{\{t\}}(F,G)=1-\E_z[\widetilde{\operatorname{val}}(\phi_z)^r]\le \gamma/4+\gamma/4<\gamma$.
\item On $x\in\Pi_{\mathrm{no}}$: at least a $1-\gamma/4$ fraction of $z\in\{0,1\}^a$ have $\widetilde{\operatorname{val}}(\phi_z)^r\le(\frac58)^r\le\gamma/4$, so $d_{\{t\}}(F,G)\ge(1-\gamma/4)(1-\gamma/4)>1-\gamma/2>1-\gamma$.
\end{itemize}
Part (c) follows from (a): the reduction in (a) is many-one, so membership in $\coAM$ (in particular in $\SZK\subseteq\coAM$) would give $\NP\subseteq\coAM$, which collapses $\PH$ to $\Sigma_2\Ptime$~\cite{BHZ}.
\end{proof}

\section{Black-box dichotomy: $O(1)$ versus $O(\log N)$ output bits}\label{sec:blackbox}

For constant output length and constant cuts, black-box empirical branching-tree estimation approximates $d_C$ in $O_{k,m,\eps}(1)$ queries; for $O(\log N)$ output bits, a single cut already forces $\Omega(2^{N/4})$ queries.

\begin{lemma}[empirical $W_1$ via covering numbers]\label{lem:covering-w1}
Let $(\cX,\rho)$ be a metric space of diameter at most $1$ admitting an $\eta$-net of size $N_\eta$. For any probability measure $\nu$ on $\cX$ and the empirical measure $\widehat\nu_r$ of $r$ i.i.d.\ draws from $\nu$,
\[
 \E\bigl[W_1(\widehat\nu_r,\nu)\bigr]\ \le\ 2\eta+\frac{\sqrt{N_\eta}}{2\sqrt r}.
\]
\end{lemma}
\begin{proof}
Map each $x\in\cX$ to a nearest point $Q(x)$ in the $\eta$-net (breaking ties measurably), so $\rho(x,Q(x))\le\eta$ everywhere. Then $W_1(\nu,Q_\#\nu)\le\eta$ and $W_1(\widehat\nu_r,Q_\#\widehat\nu_r)\le\eta$. Since $\operatorname{diam}(\cX)\le1$, $W_1(Q_\#\widehat\nu_r,Q_\#\nu)\le\TV(Q_\#\widehat\nu_r,Q_\#\nu)$. By Cauchy--Schwarz over the $N_\eta$ atoms with masses $p_1,\ldots,p_{N_\eta}$,
\[
 \E\bigl[\TV(Q_\#\widehat\nu_r,Q_\#\nu)\bigr]
 \ =\ \frac12\sum_{i=1}^{N_\eta}\E|\widehat p_i-p_i|
 \ \le\ \frac12\sum_{i=1}^{N_\eta}\sqrt{\frac{p_i(1-p_i)}{r}}
 \ \le\ \frac{\sqrt{N_\eta}}{2\sqrt r}.
\]
The triangle inequality gives the claim.
\end{proof}

\begin{theorem}[constant-query $\BPP$ approximation for $m=O(1)$]\label{thm:const-m-bpp}
Fix integers $k\ge0$, $m\ge1$ ($A=2^m$), and $\eps\in(0,1)$. Given black-box oracle access to $F,G\colon\{0,1\}^N\to\{0,1\}^m$ and a cut set $C\subseteq[N-1]$ of size $k$, there is a randomized algorithm making $O_{k,m,\eps}(1)$ oracle queries (independent of $N$) and running in time $O_{k,m,\eps}(1)$ plus the query evaluations that approximates $d_C(F,G)$ to within additive error $\eps$ with probability at least $2/3$. In particular, for constant $k$ and $m=O(1)$, approximating $d_C$ to constant additive error lies in $\BPP$.
\end{theorem}
\begin{proof}
Define nested compact metric spaces inductively: $(\cX_0,\rho_0)=([A],\mathbf 1[\cdot\ne\cdot])$, and $(\cX_j,\rho_j)=(\cP(\cX_{j-1}),W_1)$ for $1\le j\le k$, so that $\operatorname{diam}(\cX_j)\le1$ and the $C$-cut type $\tau_C(F)$ lives in $\cX_{k+1}$ with $d_C(F,G)=W_1(\tau_C(F),\tau_C(G))$ (identifying $\tau_\varnothing(F)\in\cX_1=\Delta_A$).

Each $(\cX_j,\rho_j)$ has a finite $\eta$-net of size $N_j(\eta)=O_{j,A,\eta}(1)$: for $j=0$, $N_0(\eta)=A$; if $\cX_j$ has an $\eta$-net of size $M_j$, quantizing to the net shifts measures by at most $\eta$ in $W_1$, and rounding any $p\in\Delta_{M_j}$ to the integer grid with denominator $K=\lceil M_j/(2\eta)\rceil$ (size $\binom{K+M_j-1}{M_j-1}\le(K+1)^{M_j}$) incurs $\TV\le\eta$, giving a $2\eta$-net of $\cX_{j+1}$ of size $(1+\lceil M_j/(2\eta)\rceil)^{M_j}$.

Set $\eta_0=\eps/(18(k+1))$. Construct an empirical branching-tree estimator $\widehat\tau_C(F)$ inductively on $k$:
\begin{itemize}
\item For $k=0$, draw $r_0=\lceil A/(4\eta_0^2)\rceil$ uniform inputs $x\in\{0,1\}^N$ and output the empirical histogram $\widehat\tau_\varnothing(F)\in\Delta_A$, satisfying $\E[\TV(\widehat\tau_\varnothing(F),\tau_\varnothing(F))]\le\eta_0$.
\item For $k\ge1$, draw $r_k=\lceil N_k(\eta_0)/(4\eta_0^2)\rceil$ independent uniform prefixes $p_1,\ldots,p_{r_k}\in\{0,1\}^{t_1}$, run the $(k-1)$-cut estimator independently on each $F_{p_a}$ to obtain $\widehat\tau_a\in\cX_k$, and output $\widehat\tau_C(F)=\frac1{r_k}\sum_{a=1}^{r_k}\delta_{\widehat\tau_a}$.
\end{itemize}
By Lemma~\ref{lem:covering-w1} and the triangle inequality (coupling the $r_k$ noisy atoms index-by-index to the exact draws $\tau_{C'}(F_{p_a})$), induction on $j=0,\ldots,k$ gives
\[
 \E\bigl[\rho_{j+1}(\widehat\tau_{C_j}(F),\tau_{C_j}(F))\bigr]
 \ \le\ \E[\rho_j(\widehat\tau_{C_{j-1}},\tau_{C_{j-1}})]+3\eta_0
 \ \le\ (3j+1)\eta_0,
\]
hence $\E[W_1(\widehat\tau_C(F),\tau_C(F))]\le(3k+1)\eta_0<\eps/6$ (and likewise for $G$). Outputting the value $\widehat d=W_1(\widehat\tau_C(F),\widehat\tau_C(G))$, computed bottom-up via $O_{k,m,\eps}(1)$ small linear assignment problems, satisfies $\E|\widehat d-d_C(F,G)|<\eps/3$, so Markov's inequality yields $\Pr[|\widehat d-d_C(F,G)|>\eps]<1/3$. The total query count is $r_0r_1\cdots r_k=O_{k,m,\eps}(1)$.
\end{proof}

\begin{theorem}[exponential black-box jump at $m=O(\log N)$ and $k=1$]\label{thm:log-m-lower}
Let $N\ge16$, $t\in[1,N-1]$, and let $L=2^{\ell_0}$ be the least power of two with $L\ge32(2t\ln 2+\ln 12)$, assuming $N-t\ge\ell_0$. Put $m=\ell_0+1=O(\log(t+2))$. Any randomized adaptive query algorithm that accepts with probability at least $2/3$ when $d_{\{t\}}(F,G)=0$ and rejects with probability at least $2/3$ when $d_{\{t\}}(F,G)\ge3/8$, for functions $F,G\colon\{0,1\}^N\to\{0,1\}^m$, makes at least $2^{(t-3)/2}$ queries on some input. In particular, for $t=\lfloor N/2\rfloor$ and $m=O(\log N)$, $0$-cut approximation takes $O(2^m/\eps^2)=\operatorname{poly}(N,1/\eps)$ queries whereas $1$-cut gap testing requires $\Omega(2^{N/4})$ queries.
\end{theorem}
\begin{proof}
For a table $a\in(\{0,1\}^L)^{\{0,1\}^t}$, define $F_a\colon\{0,1\}^t\times\{0,1\}^{N-t}\to\{0,1\}^{\ell_0}\times\{0,1\}$ by $F_a(p,y)=(y_{1\ldots\ell_0},\,a_{p,\,y_{1\ldots\ell_0}})$. On uniform $y$, $F_a(p,U_{N-t})$ is uniform on the $L$ points $\{(j,a_{p,j}):j\in[L]\}$. On each coordinate $j\in[L]$, two tables $a_p,b_q$ place mass $1/L$ on the same point if $a_{p,j}=b_{q,j}$ (difference $0$) and on opposite points if $a_{p,j}\ne b_{q,j}$ (total $\ell_1$ difference $2/L$, contributing $1/L$ to $\TV$). Thus $\TV(F_a(p,\cdot),F_b(q,\cdot))=\frac{1}{L}d_H(a_p,b_q)$.

Define two input distributions: under $\cD_{\mathrm{yes}}$, draw $a$ uniformly and a uniform bijection $\sigma\in S_{\{0,1\}^t}$, and set $(F,G)=(F_a,F_{a\circ\sigma})$ (so $d_{\{t\}}(F,G)=0$ always); under $\cD_{\mathrm{no}}$, draw independent uniform $a,b$ and set $(F,G)=(F_a,F_b)$. By Hoeffding's inequality, for each $(p,q)$, $\Pr[\frac1L d_H(a_p,b_q)<3/8]\le e^{-2(1/8)^2 L}=e^{-L/32}$, so by the union bound over $2^{2t}$ pairs, $\Pr_{\cD_{\mathrm{no}}}[d_{\{t\}}(F,G)<3/8]\le 2^{2t}e^{-L/32}\le1/12$.

By Yao's minimax principle, consider any deterministic $Q$-query algorithm $\mathcal A$ ($Q\le2^{t-1}$). Strengthen $\mathcal A$ so that querying $F(p,y)$ (resp.\ $G(q,y)$) reveals the entire table $a_p$ (resp.\ $b_q$). Let $P_F,P_G$ be the sets of prefixes queried to $F$ and $G$. Under $\cD_{\mathrm{no}}$, every new prefix query returns a fresh uniform vector in $\{0,1\}^L$. Under $\cD_{\mathrm{yes}}$, conditioned on no collision $\sigma(P_G)\cap P_F=\varnothing$, every new prefix query also returns a fresh uniform vector in $\{0,1\}^L$. At step $i\le Q$, a new prefix query collides with probability at most $\frac{Q}{2^t-Q}\le\frac{Q}{2^{t-1}}$, so the total collision probability is at most $Q^2/2^{t-1}$. On the other hand, distinguishing $\cD_{\mathrm{yes}}$ from $\cD_{\mathrm{no}}$ with error $1/3$ on valid instances requires advantage at least $\frac23-(\frac13+\frac1{12})=\frac14$, forcing $Q^2/2^{t-1}\ge1/4$ and hence $Q\ge2^{(t-3)/2}$.
\end{proof}

\section{$\PS$ membership via nested log-domain Sinkhorn}\label{sec:pspace}

For arbitrary cut sets $C\subseteq[N-1]$ of any size $k$ and arbitrary two-sided gaps $a<b$, approximating $d_C(F,G)$ to additive accuracy $1/\operatorname{poly}(N)$ lies in $\PS$. The key is a rounding-free log-domain Sinkhorn potential bound whose errors accumulate purely additively across cut levels.

\begin{lemma}[log-domain Sinkhorn potential bound]\label{lem:sinkhorn-log}
Let $M\ge2$ and $W\in[0,1]^{M\times M}$, with $\OT(W)=\min_{P\in U(U_M,U_M)}\langle P,W\rangle$. Fix $\eta>0$, initialize $b^{(0)}=0\in\mathbb R^M$, and for $t=1,\ldots,T$ define
\[
 a^{(t)}_i\ :=\ -\LSE\bigl(b^{(t-1)}-\eta W_{i,\cdot}\bigr),\qquad
 b^{(t)}_j\ :=\ -\LSE\bigl(a^{(t)}-\eta W_{\cdot,j}\bigr),
\]
where $\LSE(x):=\ln\bigl(\frac1M\sum_{r=1}^M e^{x_r}\bigr)$. Put $\Phi(a,b):=\frac1M\sum_{i=1}^M a_i+\frac1M\sum_{j=1}^M b_j$. Then:
\begin{enumerate}
\item[(a)] $\max_i a^{(t)}_i-\min_i a^{(t)}_i\le\eta$ and $\max_j b^{(t)}_j-\min_j b^{(t)}_j\le\eta$ for every $t\ge1$.
\item[(b)] $\OT(W)-\sqrt{\frac{2(\eta+\ln M)}{T}}\ \le\ \frac1\eta\Phi(a^{(T)},b^{(T)})\ \le\ \OT(W)+\frac{\ln M}{\eta}$.
\item[(c)] Each update $b\mapsto F_W(b)$ ($F_W(b)_i=-\LSE(b-\eta W_{i,\cdot})$) satisfies $\|F_{\widetilde W}(\tilde b)-F_W(b)\|_\infty\le\|\tilde b-b\|_\infty+\eta\|\widetilde W-W\|_\infty$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For any $i,i'\in[M]$, $(b^{(t-1)}_j-\eta W_{ij})-(b^{(t-1)}_j-\eta W_{i'j})=\eta(W_{i'j}-W_{ij})\in[-\eta,\eta]$ for all $j$. Since $\LSE$ is monotone and shift-equivariant ($\LSE(x+c\mathbf 1)=\LSE(x)+c$), $|a^{(t)}_i-a^{(t)}_{i'}|\le\eta$; likewise for $b^{(t)}$. Part (c) follows identically from shift-equivariance and monotonicity of $\LSE$.

(b) For $t\ge1$, define matrices $P^{(t-1/2)}_{ij}=\frac1{M^2}e^{a^{(t)}_i+b^{(t-1)}_j-\eta W_{ij}}$ and $P^{(t)}_{ij}=\frac1{M^2}e^{a^{(t)}_i+b^{(t)}_j-\eta W_{ij}}$. By the update definitions, $P^{(t-1/2)}$ has exact row marginals $U_M$ (hence sums to $1$), and $P^{(t)}$ has exact column marginals $U_M$ (hence sums to $1$). Let $r^{(t)}$ be the row marginal of $P^{(t)}$ and $c^{(t-1)}$ the column marginal of $P^{(t-1/2)}$. Direct substitution gives $b^{(t)}_j-b^{(t-1)}_j=\ln\frac{1/M}{c^{(t-1)}_j}$ and $a^{(t+1)}_i-a^{(t)}_i=\ln\frac{1/M}{r^{(t)}_i}$, so
\begin{align*}
 \Phi(a^{(t)},b^{(t)})-\Phi(a^{(t)},b^{(t-1)}) &= \KL(U_M\|c^{(t-1)})\ \ge\ 0,\\
 \Phi(a^{(t+1)},b^{(t)})-\Phi(a^{(t)},b^{(t)}) &= \KL(U_M\|r^{(t)})\ \ge\ \frac12\|r^{(t)}-U_M\|_1^2,
\end{align*}
using Pinsker's inequality. For any $Q\in U(U_M,U_M)$ and any $(a,b)$ whose matrix $P(a,b)$ sums to $1$,
\[
 0\ \le\ \KL(Q\|P(a,b))\ =\ \eta\langle Q,W\rangle+2\ln M-H(Q)-\Phi(a,b),
\]
where $H(Q)=-\sum_{i,j}Q_{ij}\ln Q_{ij}\ge\ln M$ (since $Q$ has uniform marginals on $[M]$). Taking $Q=P^*$ optimal gives $\Phi(a^{(t)},b^{(t)})\le\eta\,\OT(W)+\ln M\le\eta+\ln M$ for every $t\ge1$, establishing the upper bound of (b).

Since $b^{(0)}=0$ and $W\ge0$, we have $a^{(1)}\ge0$ and hence $\Phi(a^{(1)},b^{(0)})\ge0$. Telescoping the monotone increments yields
\[
 \sum_{t=1}^T\frac12\|r^{(t)}-U_M\|_1^2\ \le\ \Phi(a^{(T+1)},b^{(T)})-\Phi(a^{(1)},b^{(0)})\ \le\ \eta+\ln M,
\]
so some $t^*\in\{1,\ldots,T\}$ has $\|r^{(t^*)}-U_M\|_1\le\tau:=\sqrt{2(\eta+\ln M)/T}$. Scaling down rows of $P^{(t^*)}$ with $r^{(t^*)}_i>1/M$ by $(1/M)/r^{(t^*)}_i$ removes mass $\frac12\|r^{(t^*)}-U_M\|_1\le\tau/2$, and adding the product of the deficit row and column marginals yields a matrix $\widetilde P\in U(U_M,U_M)$ with $\langle\widetilde P,W\rangle\le\langle P^{(t^*)},W\rangle+\tau/2$ (as $W_{ij}\in[0,1]$). Thus $\langle P^{(t^*)},W\rangle\ge\OT(W)-\tau/2$. On the other hand, expanding $\sum_{i,j}P^{(t^*)}_{ij}(a^{(t^*)}_i+b^{(t^*)}_j)$ gives
\[
 \eta\langle P^{(t^*)},W\rangle+2\ln M-H(P^{(t^*)})
 \ =\ \Phi(a^{(t^*)},b^{(t^*)})+\sum_{i=1}^M\Bigl(r^{(t^*)}_i-\frac1M\Bigr)\bigl(a^{(t^*)}_i-\bar a\bigr),
\]
where $\bar a=\frac12(\max_i a^{(t^*)}_i+\min_i a^{(t^*)}_i)$. By (a), $|a^{(t^*)}_i-\bar a|\le\eta/2$ for all $i$, so the sum has absolute value at most $\tau\eta/2$. Since $H(P^{(t^*)})\le2\ln M$ and $\Phi$ is nondecreasing in $t$,
\[
 \frac1\eta\Phi(a^{(T)},b^{(T)})\ \ge\ \frac1\eta\Phi(a^{(t^*)},b^{(t^*)})\ \ge\ \langle P^{(t^*)},W\rangle-\frac\tau2\ \ge\ \OT(W)-\tau.\qedhere
\]
\end{proof}

\begin{theorem}[$\PS$ membership for arbitrary cut sets]\label{thm:anycut-pspace}
Given circuits $F,G\colon\{0,1\}^N\to\{0,1\}^m$, an \emph{arbitrary} cut set $C\subseteq[N-1]$ of any size $k\in\{0,\ldots,N-1\}$, and $\eps\in(0,1]$ with $\eps\ge1/\operatorname{poly}(N)$, an additive $\eps$-approximation to $d_C(F,G)$ can be computed in deterministic space $\operatorname{poly}(|F|+|G|,N,m,1/\eps)$. In particular, distinguishing $d_C(F,G)\le a$ from $d_C(F,G)\ge b$ ($b-a\ge1/\operatorname{poly}(N)$) lies in $\PS$.
\end{theorem}
\begin{proof}
Set $\eps_0=\eps/(k+1)\ge\eps/N$. Define a recursive space-bounded procedure $\mathsf{Approx}(F,G,C)$ returning a number in $[0,1]$ within additive error $|C|\,\eps_0$ of $d_C(F,G)$ (strictly $\le\eps$ at the top level):
\begin{itemize}
\item \emph{Base case $C=\varnothing$.} Compute $d_\varnothing(F,G)=\frac12\sum_{z\in\{0,1\}^m}|\Pr[F=z]-\Pr[G=z]|$ \emph{exactly} by looping over $z\in\{0,1\}^m$ and, for each $z$, counting hits over $y\in\{0,1\}^N$, using $O(|F|+|G|+N+m)$ space.
\item \emph{Recursive step $C=\{t_1<\cdots<t_j\}$ ($j\ge1$).} Put $\ell=t_1$, $M=2^\ell$, $C'=C-t_1$, $\eta=\frac{2\ln M}{\eps_0}$, and $T=\lceil\frac{8(\eta+\ln M)}{\eps_0^2}\rceil=O(\ell/\eps_0^3)$. Let $\widetilde W_{pq}\in[0,1]$ be the deterministic value returned by $\mathsf{Approx}(F_p,G_q,C')$, clamped to $[0,1]$. Evaluate the log-domain Sinkhorn iterates $(\tilde a^{(t)}_p,\tilde b^{(t)}_q)$ of Lemma~\ref{lem:sinkhorn-log} on $\widetilde W$ recursively (to evaluate $\tilde a^{(t)}_p$, loop over $q\in\{0,1\}^\ell$ in two passes: pass $1$ finds $M_{\max}=\max_q(\tilde b^{(t-1)}_q-\eta\widetilde W_{pq})$, and pass $2$ sums $e^{(\tilde b^{(t-1)}_q-\eta\widetilde W_{pq})-M_{\max}}\in(0,1]$, freeing all recursive space of $\tilde b^{(t-1)}_q$ and $\mathsf{Approx}(F_p,G_q,C')$ after each $q$). Return $\frac1\eta\Phi(\tilde a^{(T)},\tilde b^{(T)})$ clamped to $[0,1]$.
\end{itemize}

\emph{Precision and additive error accumulation.} In each two-pass shifted $\LSE$, at least one summand equals $e^0=1$, so the sum lies in $[1,M]$. Computing each exponential $e^u$ ($u\le0$) to additive accuracy $\delta_{\mathrm{round}}/(4M)$ via a truncated Taylor series (clamping $e^u=0$ for $u<-\ln(8M/\delta_{\mathrm{round}})$) and taking $\ln$ to error $\delta_{\mathrm{round}}/2$ computes $\LSE$ to additive error $\delta_{\mathrm{round}}$, using $B_j=O(\ell+\log(T/\eps_0))=O(N+\log(N/\eps))$ fixed-point bits per register. Choose $\delta_{\mathrm{round}}=\frac{\eta\eps_0}{16T}$ so that, by $2T$ applications of Lemma~\ref{lem:sinkhorn-log}(c) on the \emph{fixed} matrix $\widetilde W$,
\[
 \Bigl|\frac1\eta\Phi(\tilde a^{(T)},\tilde b^{(T)})-\frac1\eta\Phi(a^{(T)}_{\widetilde W},b^{(T)}_{\widetilde W})\Bigr|
 \ \le\ \frac{4T}{\eta}\delta_{\mathrm{round}}\ =\ \frac{\eps_0}{4}.
\]
By Lemma~\ref{lem:sinkhorn-log}(b) applied directly to $\widetilde W$, $|\frac1\eta\Phi(a^{(T)}_{\widetilde W},b^{(T)}_{\widetilde W})-\OT(\widetilde W)|\le\frac{\eps_0}{2}$. Finally, letting $W_{pq}=d_{C'}(F_p,G_q)$, the induction hypothesis gives $\|\widetilde W-W\|_\infty\le(j-1)\eps_0$, and since $\OT$ is $1$-Lipschitz in $\|\cdot\|_\infty$, $|\OT(\widetilde W)-\OT(W)|\le(j-1)\eps_0$. By the triangle inequality, the returned value lies within $(j-1)\eps_0+\frac34\eps_0<j\eps_0$ of $d_C(F,G)$.

\emph{Space bound.} At any point in execution, the call stack holds at most $2T_j$ active Sinkhorn frames at each cut level $j\in\{1,\ldots,k\}$ plus $O(|F|+|G|+N+m)$ bits at the leaf. Since $\sum_{j=1}^k T_j=O\bigl(\sum_{j=1}^k\ell_j/\eps_0^3\bigr)=O(k^3N/\eps^3)$ and each frame uses $O(N+\log(N/\eps))$ bits, the total space is $O\bigl((k^3N/\eps^3)(N+\log(N/\eps))+|F|+|G|+m\bigr)=\operatorname{poly}(|F|+|G|,N,m,1/\eps)$.
\end{proof}

\section{Boolean outputs: one cut, towers, and exact thresholds}\label{sec:boolean}

This section treats output length $m=1$. For Boolean $F,G$ and one cut $C=\{t\}$, write $p_F(p)\defeq\Pr_{y\sim U_{N-t}}[F(p,y)=1]$ and $p_G(q)\defeq\Pr_{y\sim U_{N-t}}[G(q,y)=1]$. Then $d_{\{t\}}$ is the one-dimensional $1$-Wasserstein distance between the laws of these biases:
\begin{equation}\label{eq:1cut-w1}
 d_{\{t\}}(F,G) \;=\; \min_{\sigma\in S_{\{0,1\}^t}} \frac{1}{2^t}\sum_{p\in\{0,1\}^t}\bigl|p_F(p) - p_G(\sigma(p))\bigr|
 \;=\; \int_0^1 \bigl|F_{\mathrm{CDF}}(u) - G_{\mathrm{CDF}}(u)\bigr|\,du,
\end{equation}
where $F_{\mathrm{CDF}}(u) \defeq \Pr_{p\sim U_t}[p_F(p)\le u]$ and $G_{\mathrm{CDF}}(u) \defeq \Pr_{q\sim U_t}[p_G(q)\le u]$. We write $\tow_0(x)\defeq x$, $\tow_{h+1}(x)\defeq 2^{\tow_h(x)}$ and $\log^* N \defeq \min\{h\ge 0 : \tow_h(1)\ge N\}$. For $m=1$ the nets in the proof of Theorem~\ref{thm:const-m-bpp} have sizes $N_1(\eta)=\poly(1/\eta)$ and $N_{j+1}(\eta)\le(O(N_j/\eta))^{N_j}$, so that algorithm makes $\tow_{k-1}(\poly(1/\eps))$ queries.

We prove three things about Boolean outputs. At inverse-polynomial accuracy, one cut stays in $\BPP$, two cuts are $\SZK$-complete at the threshold of Theorem~\ref{thm:kcut-szk}, and three cuts are $\AM$-hard (Section~\ref{sec:1cut-bpp} and Section~\ref{sec:rs-hadamard}). At constant accuracy, the tower height $k-1$ in Theorem~\ref{thm:const-m-bpp} is necessary for black-box algorithms, and with $\log^*N+O(1)$ cuts testing needs $2^{\Omega(N)}$ queries (Section~\ref{sec:tower}). For exact thresholds, an identity with bounded-alternation stochastic satisfiability makes one cut $\PP^{\NP}$-hard and $k$ cuts $\Pi_{2k}\Ptime$-hard, while one cut stays in $\PP^{\PP^{\PP}}$ (Section~\ref{sec:exact}). Table~\ref{tab:boolean} collects these results.

\begin{remark}[More cuts never help]\label{rem:more-cuts}
Hardness for $k$ cuts transfers to every $k'\ge k$. Prepend $k'-k$ fresh tape bits that $F$ and $G$ ignore and cut after each of them. At each new cut every residual of $F$ is the same function, and likewise for $G$, so the new cuts do not change the distance. The same padding preserves black-box query lower bounds.
\end{remark}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.11\textwidth}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.3\textwidth}@{}}
\toprule
\textbf{Cuts $k$} & \textbf{Black-box (const.\ $\eps$)} & \textbf{Circuits, const.\ $\eps$} & \textbf{Circuits, $\eps=1/\poly(N)$} & \textbf{Circuits, exact $d_C\le\theta$} \\
\midrule
$k=0$ & $\Theta(\eps^{-2})$ ($\BPP$) & $\BPP$ & $\BPP$ & $\PP$-complete \\
$k=1$ & $O(\eps^{-4})$ (Thm.~\ref{thm:1cut-bpp}) & $\BPP$ & $\BPP$ (Thm.~\ref{thm:1cut-bpp}) & $\PP^{\NP}$-hard, $\in\PP^{\PP^{\PP}}$ (Thm.~\ref{thm:exact-ssat-id}, Prop.~\ref{prop:1cut-ch-upper}) \\
$k=2$ & $2^{\Omega(1/\eps)}$, $2^{\poly(1/\eps)}$ (Thm.~\ref{thm:tower-lower}) & $\BPP$ (Thm.~\ref{thm:const-m-bpp}) & $\SZK$-complete$^*$ (Thm.~\ref{thm:k23-transition}) & $\SSAT_2$/$\Pi_4\Ptime$-hard (Thm.~\ref{thm:exact-ssat-id}) \\
$k=3$ & $2^{2^{\Omega(1/\eps)}}$, $2^{2^{\poly(1/\eps)}}$ (Thm.~\ref{thm:tower-lower}) & $\BPP$ (Thm.~\ref{thm:const-m-bpp}) & $\AM$-hard (Thm.~\ref{thm:k23-transition}) & $\SSAT_3$/$\Pi_6\Ptime$-hard (Thm.~\ref{thm:exact-ssat-id}) \\
const.\ $k\ge 2$ & $\tow_{k-1}(\Omega(1/\eps))$, $\tow_{k-1}(\poly(1/\eps))$ & $\BPP$ (Thm.~\ref{thm:const-m-bpp}) & $\AM$-hard ($k\ge 3$) & $\SSAT_k$/$\Pi_{2k}\Ptime$-hard \\
$k=\log^* N+O(1)$ & $\Omega(2^{N/8})$ (Cor.~\ref{cor:logstar-cut}) & $\in\PS$ (Thm.~\ref{thm:anycut-pspace}) & $\AM$-hard, $\in\PS$ & $\SSAT_k$-hard, $\in\PS$ \\
$k=N-1$ & $2^{\Omega(N/\log N)}$~\cite[Thm.~7.8]{RANK} & $\PS$-complete~\cite{CORE} & $\PS$-complete~\cite{CORE} & $\PS$-complete~\cite{CORE} \\
\bottomrule
\end{tabular}
\caption{The Boolean ($m=1$) $k$-cut causal distance complexity hierarchy. In the black-box column, a pair of entries gives the lower bound proved here and the upper bound of Theorem~\ref{thm:const-m-bpp}. Hardness entries for $k=\log^*N+O(1)$ use Remark~\ref{rem:more-cuts}; the $k=N-1$ query bound is at gap $\frac12-\lambda/N$. ($^*$At $k=2$, $\SZK$-completeness holds for Yes threshold $\delta^2/(512 S_2)$ versus $\delta=1/\poly(N)$.) The exact entry at $k=1$ is what this paper proves; the problem is $\PP^{\PP^{\PP}}$-complete by~\cite{PRIV}.}
\label{tab:boolean}
\end{table}

\subsection{One cut: an $O(\eps^{-4})$-query estimator}\label{sec:1cut-bpp}

At $k=1$ cut, the residual space of a Boolean function is the one-dimensional interval $[0,1]$, whose empirical $W_1$ error concentrates at rate $O(r_1^{-1/2})$ without any exponential dependence on $1/\eps$.

\begin{theorem}[$1$-cut Boolean distance in $\BPP$ at inverse-polynomial accuracy]\label{thm:1cut-bpp}
For every $N\ge 2$, every cut $t\in[N-1]$, and every $\eps\in(0,1)$, there is a non-adaptive randomized black-box algorithm making $O(\eps^{-4})$ queries to Boolean functions $F,G\colon\{0,1\}^N\to\{0,1\}$ (running in time $\poly(N,1/\eps)$ for circuits) that outputs $\widehat d$ with $|\widehat d - d_{\{t\}}(F,G)| \le \eps$ with probability at least $\frac{2}{3}$. In particular, approximating Boolean $1$-cut causal distance to any inverse-polynomial additive accuracy $\eps = 1/\poly(N)$ lies in $\BPP$.
\end{theorem}
\begin{proof}
Set $r_1 \defeq \lceil 576/\eps^2\rceil$ and $r_2 \defeq \lceil 576/\eps^2\rceil$. Sample i.i.d.\ prefixes $p_1,\dots,p_{r_1}\sim U_t$ and $q_1,\dots,q_{r_1}\sim U_t$. For each $i\in[r_1]$, sample $r_2$ i.i.d.\ suffixes $y_{i,1},\dots,y_{i,r_2}\sim U_{N-t}$ and $z_{i,1},\dots,z_{i,r_2}\sim U_{N-t}$, and form the empirical biases
\[
 \hat p_i \;\defeq\; \frac{1}{r_2}\sum_{j=1}^{r_2} F(p_i, y_{i,j}), \qquad
 \hat q_i \;\defeq\; \frac{1}{r_2}\sum_{j=1}^{r_2} G(q_i, z_{i,j}).
\]
Sort $(\hat p_1,\dots,\hat p_{r_1})$ as $\hat p_{(1)}\le\cdots\le\hat p_{(r_1)}$ and $(\hat q_1,\dots,\hat q_{r_1})$ as $\hat q_{(1)}\le\cdots\le\hat q_{(r_1)}$, and output $\widehat d \defeq \frac{1}{r_1}\sum_{i=1}^{r_1}|\hat p_{(i)} - \hat q_{(i)}| = W_1(\hat\mu_{\mathrm{emp}},\hat\nu_{\mathrm{emp}})$.

Let $\mu_F \defeq \mathrm{law}(p_F(U_t))$, $\mu_{\mathrm{emp}} \defeq \frac{1}{r_1}\sum_{i=1}^{r_1}\delta_{p_F(p_i)}$, and $\hat\mu_{\mathrm{emp}} \defeq \frac{1}{r_1}\sum_{i=1}^{r_1}\delta_{\hat p_i}$ (and symmetrically $\nu_G, \nu_{\mathrm{emp}}, \hat\nu_{\mathrm{emp}}$). By the triangle inequality for $W_1$,
\[
 \bigl|\widehat d - d_{\{t\}}(F,G)\bigr|
 \;\le\; W_1(\hat\mu_{\mathrm{emp}},\mu_{\mathrm{emp}}) + W_1(\mu_{\mathrm{emp}},\mu_F)
       + W_1(\hat\nu_{\mathrm{emp}},\nu_{\mathrm{emp}}) + W_1(\nu_{\mathrm{emp}},\nu_G).
\]
For the inner estimation error, pairing $\hat p_i$ with $p_F(p_i)$ gives $W_1(\hat\mu_{\mathrm{emp}},\mu_{\mathrm{emp}}) \le \frac{1}{r_1}\sum_{i=1}^{r_1}|\hat p_i - p_F(p_i)|$. Conditioned on $p_i$, $\E[|\hat p_i - p_F(p_i)|\mid p_i] \le \sqrt{\mathrm{Var}(\hat p_i\mid p_i)} \le \frac{1}{2\sqrt{r_2}}$, so $\E[W_1(\hat\mu_{\mathrm{emp}},\mu_{\mathrm{emp}})] \le \frac{1}{2\sqrt{r_2}}$. By Markov's inequality, $\Pr[W_1(\hat\mu_{\mathrm{emp}},\mu_{\mathrm{emp}}) > \frac{\eps}{4}] \le \frac{2}{\eps\sqrt{r_2}} \le \frac{1}{12}$.

For the outer sampling error, let $\widehat F_{r_1}(u) \defeq \frac{1}{r_1}\sum_{i=1}^{r_1}\mathbf{1}[p_F(p_i)\le u]$ be the empirical CDF of $\mu_{\mathrm{emp}}$. By~\eqref{eq:1cut-w1}, Tonelli's theorem, and Cauchy--Schwarz,
\[
 \E\bigl[W_1(\mu_{\mathrm{emp}},\mu_F)\bigr]
 \;=\; \int_0^1 \E\bigl[|\widehat F_{r_1}(u) - F_{\mathrm{CDF}}(u)|\bigr]\,du
 \;\le\; \int_0^1 \sqrt{\frac{F_{\mathrm{CDF}}(u)(1-F_{\mathrm{CDF}}(u))}{r_1}}\,du
 \;\le\; \frac{1}{2\sqrt{r_1}}.
\]
By Markov's inequality, $\Pr[W_1(\mu_{\mathrm{emp}},\mu_F) > \frac{\eps}{4}] \le \frac{2}{\eps\sqrt{r_1}} \le \frac{1}{12}$. Applying the same two bounds to $G$ and taking a union bound over all four events gives $|\widehat d - d_{\{t\}}(F,G)|\le\eps$ with probability at least $1 - \frac{4}{12} = \frac{2}{3}$, using $2 r_1 r_2 = O(\eps^{-4})$ queries.
\end{proof}

\subsection{A bias embedding and the inverse-polynomial gap}\label{sec:rs-hadamard}

To show that two and three cuts leave $\BPP$ at inverse-polynomial gap (unless $\SZK=\BPP$, respectively $\NP\subseteq\BPP$), we embed arbitrary $m$-bit equality into $1$-cut Boolean causal distance using only $O(\log m)$ extra bits and $2$ extra cuts, with a tight constant multiplicative distortion ($\frac{3}{4}$ vs.\ $1$).

\begin{lemma}[Disjoint-interval bias embedding of $m$-bit colours]\label{lem:rs-hadamard-bias}
For every $m\ge 1$, let $q = 2^\ell$ be the least power of two with $q \ge 4m$ (so $q < 8m$) and put $M_0 \defeq q^2 < 64 m^2$. There is an explicit polynomial-size Boolean circuit $B_m\colon \{0,1\}^m \times \{0,1\}^{2\ell} \times \{0,1\}^{2\ell+1} \to \{0,1\}$ such that, viewing $B_m(c;\cdot,\cdot)$ as a $1$-cut Boolean function on $\{0,1\}^{2\ell}\times\{0,1\}^{2\ell+1}$ with cut $t^* = 2\ell$:
\begin{enumerate}[nosep,label=(\alph*)]
\item For every $c\in\{0,1\}^m$, $d_{\{t^*\}}(B_m(c), B_m(c)) = 0$.
\item For every distinct pair $c\neq c'\in\{0,1\}^m$,
\[
 \frac{3}{16 M_0} \;<\; d_{\{t^*\}}\bigl(B_m(c), B_m(c')\bigr) \;\le\; \frac{1}{4 M_0}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Identify $\{0,1\}^\ell$ with the finite field $\mathbb F_q$ (using an explicit irreducible polynomial of degree $\ell$ over $\F$). For $c=(c_0,\dots,c_{m-1})\in\{0,1\}^m$, define the degree-$<m$ polynomial $P_c(t) \defeq \sum_{r=0}^{m-1} c_r t^r \in \mathbb F_q$, and define the Reed--Solomon concatenated with Hadamard codeword $E(c)\in\{0,1\}^{M_0}$ indexed by $j = (t,\xi)\in\mathbb F_q\times\mathbb F_q \cong \{0,1,\dots,M_0-1\}$ via
\[
 E(c)_j \;\defeq\; \langle P_c(t),\, \xi\rangle_{\F} \;\in\; \{0,1\}.
\]
For any $c\neq c'$, the nonzero polynomial $P_c - P_{c'}$ has at most $m-1 < q/4$ roots $t\in\mathbb F_q$. At each root $t$, $E(c)_{t,\xi} = E(c')_{t,\xi}$ for all $\xi\in\mathbb F_q$; at each non-root $t$ (at least $q - (m-1) > \frac{3}{4}q$ points), $\xi\mapsto\langle P_c(t)-P_{c'}(t),\xi\rangle_{\F}$ is a nonzero linear functional on $\F^\ell$ and equals $1$ on exactly $q/2$ values of $\xi$. Therefore
\begin{equation}\label{eq:rsh-ham}
 \frac{3}{8}\,M_0 \;<\; \Ham\bigl(E(c), E(c')\bigr) \;\le\; \frac{1}{2}\,M_0 \qquad\text{for all } c\neq c'.
\end{equation}

Now define $B_m(c; j, u)$ for $j\in\{0,1\}^{2\ell}\cong\{0,\dots,M_0-1\}$ and $u\in\{0,1\}^{2\ell+1}\cong\{0,\dots,2M_0-1\}$ by
\[
 B_m(c; j, u) \;\defeq\; \mathbf{1}\bigl[u < 2j + E(c)_j\bigr].
\]
For each $j\in\{0,\dots,M_0-1\}$, the conditional bias of $B_m(c)$ is $\beta_c(j) \defeq \Pr_u[B_m(c;j,u)=1] = \frac{2j + E(c)_j}{2M_0} \in \bigl\{\frac{2j}{2M_0},\, \frac{2j+1}{2M_0}\bigr\}$. Because $\beta_c(0) < \beta_c(1) < \cdots < \beta_c(M_0-1)$ holds in strict ascending order for \emph{every} $c\in\{0,1\}^m$, the optimal $1$-dimensional $W_1$ coupling in~\eqref{eq:1cut-w1} matches index $j$ with index $j$ identically:
\[
\begin{aligned}
 d_{\{t^*\}}\bigl(B_m(c), B_m(c')\bigr)
 &\;=\; \frac{1}{M_0}\sum_{j=0}^{M_0-1}\bigl|\beta_c(j) - \beta_{c'}(j)\bigr|\\
 &\;=\; \frac{1}{M_0}\sum_{j=0}^{M_0-1}\frac{|E(c)_j - E(c')_j|}{2M_0}
 \;=\; \frac{\Ham(E(c), E(c'))}{2 M_0^2}.
\end{aligned}
\]
Combining this exact identity with~\eqref{eq:rsh-ham} yields $\frac{3}{16 M_0} < d_{\{t^*\}}(B_m(c),B_m(c')) \le \frac{1}{4 M_0}$.
\end{proof}

\begin{theorem}[Boolean $k$-cut distance at inverse-polynomial gap]\label{thm:k23-transition}
For succinct Boolean circuits $F,G\colon\{0,1\}^N\to\{0,1\}$ at inverse-polynomial gap $\eps = 1/\poly(N)$:
\begin{enumerate}[nosep,label=(\alph*)]
\item \emph{($k=1$ cut)} Additive $1/\poly(N)$-approximation lies in $\BPP$ (Theorem~\ref{thm:1cut-bpp}).
\item \emph{($k=2$ cuts)} There is a polynomial $M_0 = \poly(N)$ such that distinguishing $d_{\{t_1,t_2\}}(F,G) \le \frac{\delta^2}{512 S_2}$ from $d_{\{t_1,t_2\}}(F,G) \ge \delta$ (for $\delta = \frac{1}{16 M_0} = 1/\poly(N)$ and $S_2 = \poly(N)$ the $2$-cut branching-tree size of Theorem~\ref{thm:kcut-szk}) is $\SZK$-complete.
\item \emph{($k=3$ cuts)} There is a polynomial $M_0 = \poly(N)$ such that distinguishing $d_{\{t_1,t_2,t_3\}}(F,G) \le \frac{1}{32 M_0}$ from $d_{\{t_1,t_2,t_3\}}(F,G) \ge \frac{5}{32 M_0}$ is $\AM$-hard (and $\NP$-hard even when $M_0 = O(\log^2 N)$). In particular, Boolean $3$-cut causal distance at $1/\poly(N)$ gap lies in neither $\SZK$ nor $\coAM$ unless $\PH = \Sigma_2\Ptime$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(b)} Membership in $\SZK$ for Yes threshold $\delta^2/(512 S_2)$ versus $\delta = 1/\poly(N)$ follows directly from Theorem~\ref{thm:kcut-szk} (which applies to all constant $k$ and all $\delta\ge 1/\poly(N)$). For $\SZK$-hardness, take an instance $(F_0,G_0)$ of Statistical Difference $\mathrm{SD}^{2^{-n}, 1-2^{-n}}$~\cite{SV03}, where $F_0,G_0\colon\{0,1\}^n\to\{0,1\}^m$ ($m=\poly(n)$). Append blocks $j\in\{0,1\}^{2\ell}$ and $u\in\{0,1\}^{2\ell+1}$ from Lemma~\ref{lem:rs-hadamard-bias} (giving $N = n + 4\ell + 1$ bits and two cuts $t_1 = n$, $t_2 = n + 2\ell$), and define Boolean circuits
\[
 F(x, j, u) \;\defeq\; B_m(F_0(x); j, u), \qquad G(y, j, u) \;\defeq\; B_m(G_0(y); j, u).
\]
By the recursive definition of $d_{\{t_1,t_2\}}$ and Lemma~\ref{lem:rs-hadamard-bias},
\[
 d_{\{t_1,t_2\}}(F,G) \;=\; \min_{\pi\in\Pi(U_n,U_n)} \E_{(x,y)\sim\pi}\Bigl[d_{\{t^*\}}\bigl(B_m(F_0(x)),\, B_m(G_0(y))\bigr)\Bigr].
\]
Since $d_{\{t^*\}}(B_m(c),B_m(c'))$ is $0$ when $c=c'$ and lies in $(\frac{3}{16M_0}, \frac{1}{4M_0}]$ when $c\neq c'$,
\[
 \frac{3}{16 M_0}\,\TV(F_0,G_0) \;\le\; d_{\{t_1,t_2\}}(F,G) \;\le\; \frac{1}{4 M_0}\,\TV(F_0,G_0).
\]
On YES instances ($\TV\le 2^{-n}$), $d_{\{t_1,t_2\}}(F,G) \le \frac{2^{-n}}{4 M_0} \ll \frac{\delta^2}{512 S_2}$ for large $n$; on NO instances ($\TV \ge 1-2^{-n}$), $d_{\{t_1,t_2\}}(F,G) \ge \frac{3(1-2^{-n})}{16 M_0} > \frac{1}{16 M_0} = \delta$.

\emph{(c)} Invoke Theorem~\ref{thm:twosided-am-hard}: for $\gamma = \frac{1}{10}$, distinguishing $d_{\{t_1\}}(F_1,G_1) \le \frac{1}{10}$ from $d_{\{t_1\}}(F_1,G_1) \ge \frac{9}{10}$ for multi-bit circuits $F_1,G_1\colon\{0,1\}^{n_1+n_2}\to\{0,1\}^m$ with $1$ cut at $t_1 = n_1$ is $\AM$-hard for $m=\poly(N)$ (and $\NP$-hard already for $m=O(\log N)$), under deterministic polynomial-time reductions; that theorem places the cut at the middle of the tape, so $n_1=\lfloor (n_1+n_2)/2\rfloor$. Append blocks $j\in\{0,1\}^{2\ell}$ and $u\in\{0,1\}^{2\ell+1}$ from Lemma~\ref{lem:rs-hadamard-bias} (giving cuts $t_1 = n_1$, $t_2 = n_1 + n_2$, $t_3 = n_1 + n_2 + 2\ell$), and define Boolean circuits
\[
 F(p, y, j, u) \;\defeq\; B_m(F_1(p,y); j, u), \qquad G(q, z, j, u) \;\defeq\; B_m(G_1(q,z); j, u).
\]
For every fixed prefix pair $(p,q)\in\{0,1\}^{t_1}\times\{0,1\}^{t_1}$, the argument of~(b) yields
\[
 \frac{3}{16 M_0}\,\TV\bigl((F_1)_p, (G_1)_q\bigr)
 \;\le\; d_{\{n_2,\, n_2+2\ell\}}(F_p, G_q)
 \;\le\; \frac{1}{4 M_0}\,\TV\bigl((F_1)_p, (G_1)_q\bigr).
\]
Minimizing over bijections $\sigma\in S_{\{0,1\}^{t_1}}$ gives
\[
 \frac{3}{16 M_0}\,d_{\{t_1\}}(F_1,G_1)
 \;\le\; d_{\{t_1,t_2,t_3\}}(F,G)
 \;\le\; \frac{1}{4 M_0}\,d_{\{t_1\}}(F_1,G_1).
\]
On YES instances ($d_{\{t_1\}}\le\frac{1}{10}$), $d_{\{t_1,t_2,t_3\}}(F,G) \le \frac{1}{40 M_0} < \frac{1}{32 M_0}$. On NO instances ($d_{\{t_1\}}\ge\frac{9}{10}$), $d_{\{t_1,t_2,t_3\}}(F,G) \ge \frac{27}{160 M_0} > \frac{5}{32 M_0}$. If the problem lay in $\coAM$ (in particular, if it lay in $\SZK\subseteq\AM\cap\coAM$), then $\AM\subseteq\coAM$, so $\coNP\subseteq\AM$ and $\PH=\Sigma_2\Ptime$ by Boppana, H\aa stad and Zachos~\cite{BHZ}.
\end{proof}

\subsection{Tower lower bounds at constant gap}\label{sec:tower}

At constant additive error, Theorem~\ref{thm:const-m-bpp} gives a black-box algorithm for Boolean $k$-cut distance with $\tow_{k-1}(\poly(1/\eps))$ queries. We show that a tower of height $k-1$ is necessary, and that constant-gap black-box testing becomes exponential in $N$ at $k=\log^*N+O(1)$ cuts.

A packing built level by level loses a factor at each cut, and a constant factor per level would shrink the separation exponentially in $k$. Choosing sparse subsets whose overlap shrinks as $\eta_j = \frac{1}{4j^2}$ keeps the cumulative distortion bounded below by the Euler product $\prod_{j=2}^\infty (1 - \frac{1}{4j^2}) = \frac{8}{3\pi} > \frac{4}{5}$.

\begin{lemma}[Tower packing in the Boolean $k$-cut metric]\label{lem:tower-packing}
For every $\delta_0 \in (0, 10^{-4}]$ and every integer $h \ge 1$, there exist an explicit block-cut tuple $C_h$ of size $h$ on $N_h$ bits and a family $\mathcal{F}_h = \{f_1,\dots,f_{M_h}\}$ of Boolean functions $f_a\colon\{0,1\}^{N_h}\to\{0,1\}$ such that:
\begin{enumerate}[nosep,label=(\alph*)]
\item \emph{(Separation)} For all distinct $a,b\in[M_h]$,
\[
 d_{C_h}(f_a, f_b) \;\ge\; \frac{8}{3\pi}\,\delta_0 \;>\; \frac{4}{5}\,\delta_0.
\]
\item \emph{(Tower packing size)} $M_1 \ge 2^{0.18 r}$ with $r \defeq 2^{\lfloor\log_2(1/(8\delta_0))\rfloor} \ge \frac{1}{16\delta_0}$, and for every $j\ge 2$,
\[
 M_j \;\ge\; \exp\!\left(\frac{M_{j-1}}{1024\,j^4}\right) \;\ge\; 2^{\sqrt{M_{j-1}}}.
\]
In particular, $M_h = \tow_h(\Omega(1/\delta_0))$.
\item \emph{(Tape length)} $N_1 = 2\log_2 r + 1$, and $N_j \le N_{j-1} + \log_2 M_{j-1}$ for every $j\ge 2$; in particular $N_h \le 2\log_2 M_{h-1}$ for all $h\ge 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
We construct $(\mathcal{F}_j, C_j, N_j)$ inductively on $j=1,2,\dots,h$ with pairwise separation at least $\delta_j \defeq \delta_0 \prod_{i=2}^j (1 - \frac{1}{4i^2})$. By Euler's product formula $\frac{\sin(\pi x)}{\pi x} = \prod_{i=1}^\infty(1 - x^2/i^2)$ evaluated at $x=\frac{1}{2}$,
\[
 \prod_{i=2}^\infty\left(1 - \frac{1}{4i^2}\right) \;=\; \frac{4}{3}\cdot\frac{\sin(\pi/2)}{\pi/2} \;=\; \frac{8}{3\pi} \;>\; \frac{4}{5},
\]
so $\delta_j > \frac{4}{5}\delta_0$ for all $j\ge 1$.

\emph{Base case $j=1$.} Since $\delta_0 \le 10^{-4}$, we have $r = 2^{\lfloor\log_2(1/(8\delta_0))\rfloor} \ge 512$ and $r \in (\frac{1}{16\delta_0}, \frac{1}{8\delta_0}]$. Let $\mathcal{C}_1\subseteq\{0,1\}^r$ be a Gilbert--Varshamov binary code of minimum Hamming distance at least $\lceil r/4\rceil$. Using $\sum_{i=0}^{\lceil r/4\rceil - 1}\binom{r}{i} \le 2^{H_2(1/4) r}$ with $H_2(1/4) < 0.812$, we obtain
\[
 M_1 \;=\; |\mathcal{C}_1| \;\ge\; 2^{(1-H_2(1/4))r} \;>\; 2^{0.18 r} \;\ge\; 2^{92}.
\]
For each $c\in\mathcal{C}_1$, define $f_c\colon\{0,1\}^{\log_2 r}\times\{0,1\}^{\log_2(2r)}\to\{0,1\}$ by $f_c(i,u)\defeq\mathbf{1}[u < 2i + c_i]$ (with single cut $C_1 = \{\log_2 r\}$ and $N_1 = 2\log_2 r + 1$). Exactly as in Lemma~\ref{lem:rs-hadamard-bias}, for all distinct $c,c'\in\mathcal{C}_1$,
\[
 d_{C_1}(f_c, f_{c'}) \;=\; \frac{\Ham(c,c')}{2 r^2} \;\ge\; \frac{r/4}{2 r^2} \;=\; \frac{1}{8r} \;\ge\; \delta_0 \;=\; \delta_1.
\]

\emph{Inductive step $j-1 \to j$ ($j\ge 2$).} Put $\eta_j \defeq \frac{1}{4j^2}$, let $b_j \defeq \lfloor\log_2(\frac{\eta_j}{4}M_{j-1})\rfloor$, and set $L_j \defeq 2^{b_j}$, so $\frac{\eta_j}{8}M_{j-1} < L_j \le \frac{\eta_j}{4}M_{j-1}$ (well-defined since $M_{j-1}\ge 2^{92} \ge 16 j^2$ for $j=2$, and inductively $M_{j-1} \ge 2^{\sqrt{M_{j-2}}} \gg 1024^2 j^8$ for all $j\ge 2$).

Choose $M_j \defeq \lfloor\exp(\frac{M_{j-1}}{1024 j^4})\rfloor$ independent uniformly random $L_j$-element subsets $S_1,\dots,S_{M_j}\subseteq[M_{j-1}]$. For any fixed pair $a<b$, $|S_a\cap S_b|$ is hypergeometric with mean $\mu = L_j^2/M_{j-1} \le \frac{\eta_j}{4}L_j$. By the Chernoff bound for hypergeometric random variables (negative association),
\[
 \Pr\bigl[|S_a\cap S_b| > \eta_j L_j\bigr] \;\le\; \exp\!\left(-\frac{\eta_j L_j}{4}\right) \;\le\; \exp\!\left(-\frac{\eta_j^2 M_{j-1}}{32}\right) \;=\; \exp\!\left(-\frac{M_{j-1}}{512\,j^4}\right).
\]
Since $\binom{M_j}{2}\exp(-\frac{M_{j-1}}{512 j^4}) < \frac{1}{2}$, there exists a deterministic family $\{S_1,\dots,S_{M_j}\}$ with $|S_a\cap S_b|\le\eta_j L_j$ for all $a\neq b$. For each $a\in[M_j]$, list $S_a = \{s_{a,0},\dots,s_{a,L_j-1}\}$ and define $g_a\colon\{0,1\}^{b_j}\times\{0,1\}^{N_{j-1}}\to\{0,1\}$ by $g_a(p,y) \defeq f_{s_{a,p}}(y)$, with cut set $C_j = \{b_j\} \cup (C_{j-1}+b_j)$ of size $j$ and tape length $N_j = N_{j-1}+b_j \le N_{j-1}+\log_2 M_{j-1}$.

For any $a\neq b$ and any bijection $\sigma\in S_{\{0,1\}^{b_j}}$, at least $L_j - |S_a\cap S_b| \ge (1-\eta_j)L_j$ indices $p\in\{0,1\}^{b_j}$ have $s_{a,p} \neq s_{b,\sigma(p)}$, and each such pair has $d_{C_{j-1}}(f_{s_{a,p}}, f_{s_{b,\sigma(p)}}) \ge \delta_{j-1}$. Hence
\[
 d_{C_j}(g_a, g_b) \;\ge\; (1-\eta_j)\,\delta_{j-1} \;=\; \delta_j.
\]
Finally, since $M_{j-1}\ge 2^{92}$ at $j=2$ and inductively $M_{j-1} \ge 1024^2 j^8$ for all $j\ge 2$, we have $\frac{M_{j-1}}{1024 j^4} \ge \sqrt{M_{j-1}}$, giving $M_j \ge 2^{\sqrt{M_{j-1}}}$ and $N_h = N_1 + \sum_{j=2}^h b_j \le 2\log_2 M_{h-1}$. In the other direction, keeping only $\lceil 2^{0.18r}\rceil$ codewords at the base and using $M_j\le e^{M_{j-1}}$, we also have $M_h\le\tow_h(O(1/\delta_0))$; this is what makes the tape length in Theorem~\ref{thm:tower-lower} a tower of height $k-2$.
\end{proof}

\begin{theorem}[Tower-height-$(k-1)$ adaptive query lower bound for Boolean $k$-cut distance]\label{thm:tower-lower}
There is an absolute constant $c_0 > 0$ such that for every integer $k\ge 2$ and every $\eps\in(0, 4\cdot 10^{-5}]$, whenever $N \ge \tow_{k-2}(c_0/\eps)$, there exists a cut set $C\subseteq[N-1]$ of size $k$ such that every adaptive randomized black-box algorithm distinguishing $d_C(F,G) = 0$ from $d_C(F,G) \ge \eps$ on Boolean functions $F,G\colon\{0,1\}^N\to\{0,1\}$ with probability at least $\frac{2}{3}$ requires
\[
 Q \;=\; \tow_{k-1}\!\bigl(\Omega(1/\eps)\bigr) \qquad\text{queries}.
\]
In particular, at $k=2$ cuts the query complexity jumps exponentially from $O(\eps^{-4})$ ($k=1$) to $2^{\Omega(1/\eps)}$ ($k=2$). The covering-number algorithm of Theorem~\ref{thm:const-m-bpp} makes $\tow_{k-1}(\poly(1/\eps))$ queries, so the tower height $k-1$ is tight; at the top of the tower the two bounds differ by a polynomial in $1/\eps$.
\end{theorem}

\begin{proof}
Put $\delta_0 \defeq \frac{5}{2}\eps \le 10^{-4}$. Apply Lemma~\ref{lem:tower-packing} with $h = k - 1$ to obtain a family $\mathcal{F}_{k-1} = \{f_1,\dots,f_M\}$ on $N_{k-1}$ bits with $k-1$ cuts $C_{k-1}$, pairwise distance $d_{C_{k-1}}(f_a,f_b) > \frac{4}{5}\delta_0 = 2\eps$, and size $M = M_{k-1} = \tow_{k-1}(\Omega(1/\eps))$. Rounding $M$ down to the largest power of two $M^* = 2^{t_1}$ (so $M^* > M/2$ and $t_1 = \log_2 M^*$) leaves $N_{k-1} + t_1 \le 2\log_2 M_{k-2} + \log_2 M_{k-1} = \tow_{k-2}(O(1/\eps)) \le N$; pad any remaining bits as dummy ignored coordinates, and set $C \defeq \{t_1\} \cup (C_{k-1} + t_1)$ (size $k$).

Define two distributions over pairs $(F,G)\colon\{0,1\}^{t_1}\times\{0,1\}^{N_{k-1}}\to\{0,1\}$:
\begin{itemize}[nosep]
\item \emph{YES distribution $\mathcal{D}_{\mathrm{yes}}$:} Choose independent uniform bijections $\pi_F,\pi_G\colon\{0,1\}^{t_1}\to[M^*]$, and set $F(p,y)\defeq f_{\pi_F(p)}(y)$, $G(q,y)\defeq f_{\pi_G(q)}(y)$. Then $d_C(F,G) = 0$ (matching $p\mapsto\pi_G^{-1}(\pi_F(p))$).
\item \emph{NO distribution $\mathcal{D}_{\mathrm{no}}$:} Choose a uniformly random bijection $\pi_F\colon\{0,1\}^{t_1}\to[M^*]$, a uniformly random subset $A\subset[M^*]$ of size $M^*/2$, and a uniformly random $2$-to-$1$ surjection $\pi_G\colon\{0,1\}^{t_1}\to A$. Set $F(p,y)\defeq f_{\pi_F(p)}(y)$ and $G(q,y)\defeq f_{\pi_G(q)}(y)$. Deterministically, exactly half of $F$'s prefixes map outside $A$ and must be paired with functions in $A$ at $(k-1)$-cut distance $> 2\eps$, so $d_C(F,G) > \frac{1}{2}\cdot 2\eps = \eps$.
\end{itemize}

Let $\mathcal{A}$ be any deterministic $Q$-query adaptive algorithm (by Yao's minimax principle, it suffices to bound deterministic algorithms against $\mathcal{D}_{\mathrm{yes}}$ vs.\ $\mathcal{D}_{\mathrm{no}}$). Strengthen $\mathcal{A}$ so that whenever it queries $F(p,y)$ (resp.\ $G(q,y)$), it receives the \emph{entire index} $\pi_F(p)\in[M^*]$ (resp.\ $\pi_G(q)\in[M^*]$) for free, and suppose $\mathcal{A}$ inspects $Q_F$ distinct prefixes of $F$ and $Q_G$ distinct prefixes of $G$ ($Q_F + Q_G \le Q$). Call a transcript \emph{collision-free} if all $Q_F + Q_G$ revealed indices are pairwise distinct.

The two distributions agree until a collision. Fix a history with no collision so far, in which $f$ indices of $F$ and $g$ indices of $G$ have been revealed, and let the next query be at a prefix not queried before on that side.
\begin{itemize}[nosep]
\item A new $F$-prefix receives, under both distributions, an index uniform over the $M^*-f$ indices not yet used by $F$ (the map $\pi_F$ is independent of $G$). It collides with probability at most $g/(M^*-f)$.
\item A new $G$-prefix under $\mathcal{D}_{\mathrm{yes}}$ receives an index uniform over the $M^*-g$ indices not yet used by $G$. Under $\mathcal{D}_{\mathrm{no}}$, view $\pi_G$ as a uniform perfect matching of the $M^*$ prefixes together with an injective uniform labelling of the $M^*/2$ pairs by $[M^*]$. Given that the $g$ queried prefixes are pairwise unmatched, the new prefix is matched to one of them with probability $g/(M^*-g)$; otherwise its pair receives a label uniform over the $M^*-g$ unused labels.
\end{itemize}
Conditioned on the history and on no collision at this step, the new index is in every case uniform over the $M^*-f-g$ indices not yet revealed. Hence every collision-free transcript has the same probability under $\mathcal{D}_{\mathrm{yes}}$ and $\mathcal{D}_{\mathrm{no}}$ once we condition on being collision-free, and the probability of a collision at the $i$-th query is at most $(i-1)/(M^*-i+1)$ under either distribution. Therefore
\[
 \Pr[\mathrm{coll}] \;\le\; \sum_{i=1}^{Q}\frac{i-1}{M^*-Q} \;\le\; \frac{Q^2}{2(M^*-Q)}
\]
under both distributions, and the distinguishing advantage of $\mathcal{A}$ is at most the larger of the two collision probabilities. If $Q\le M^*/2$ this is at most $Q^2/M^*$, so advantage $\ge\frac13$ requires $Q \ge \sqrt{M^*/3}$; if $Q>M^*/2$ the same bound holds trivially. Since $M^*>M_{k-1}/2$ and $\sqrt{\tow_{k-1}(x)}\ge\tow_{k-1}(x/2)$, we get $Q = \Omega(\sqrt{M_{k-1}}) = \tow_{k-1}(\Omega(1/\eps))$.
\end{proof}

\begin{corollary}[Exponential black-box barrier at $k = \log^* N + O(1)$ cuts and constant gap]\label{cor:logstar-cut}
There exist absolute constants $\eps_0 > 0$ and $C_0 > 0$ such that for all sufficiently large $N$, there is a cut set $C\subseteq[N-1]$ of size $k \le \log^* N + C_0$ for which every adaptive black-box algorithm distinguishing $d_C(F,G)=0$ from $d_C(F,G)\ge\eps_0$ on Boolean functions $F,G\colon\{0,1\}^N\to\{0,1\}$ with probability $\ge\frac{2}{3}$ requires $\Omega(2^{N/8})$ queries.
\end{corollary}
\begin{proof}
Fix $\eps_0 = 4\cdot 10^{-5}$ ($\delta_0 = 10^{-4}$ in Lemma~\ref{lem:tower-packing}), and let $k\ge 2$ be the least integer such that $M_{k-1} \ge 2^{\lfloor N/4\rfloor}$. Because $M_j \ge 2^{\sqrt{M_{j-1}}}$, we have $k \le \log^* N + C_0$ for an absolute constant $C_0$. By minimality of $k$, $M_{k-2} < 2^{\lfloor N/4\rfloor}$, so by Lemma~\ref{lem:tower-packing}(c), $N_{k-1} \le 2\log_2 M_{k-2} < N/2$ (for large $N$). Truncate $\mathcal{F}_{k-1}$ to an arbitrary subfamily of size $M^* = 2^{\lfloor N/4\rfloor} \le M_{k-1}$ (setting $t_1 = \lfloor N/4\rfloor$), pad the remaining $N - N_{k-1} - t_1 > N/4$ bits as dummy coordinates, and run the exact same $\mathcal{D}_{\mathrm{yes}}$ vs.\ $\mathcal{D}_{\mathrm{no}}$ proof as in Theorem~\ref{thm:tower-lower}. Any algorithm with advantage $\ge\frac{1}{3}$ requires $Q \ge \sqrt{M^*/3} = \Omega(2^{N/8})$ queries.
\end{proof}

\subsection{Exact thresholds and stochastic satisfiability}\label{sec:exact}

We now turn to the \emph{exact-threshold} decision problem for succinct Boolean circuits: given Boolean circuits $F$ and $G$ on $N$ input bits, a cut set $C$ of size $k$, and a rational threshold $\theta$, decide whether $d_C(F,G) \le \theta$. Recall that at $k=0$, $d_\varnothing(F,G) = |\Pr[F=1]-\Pr[G=1]|$, so deciding $d_\varnothing(F,G)\le\theta$ is $\PP$-complete (it is the intersection of two $\PP$ conditions, and $\PP$ is closed under intersection~\cite{BRS95}). One cut already makes the exact-threshold problem $\PP^{\NP}$-hard, and $k$ cuts make it hard for $k$-alternation stochastic satisfiability ($\SSAT_k$)~\cite{Papadimitriou85,LGM98}, hence $\Pi_{2k}\Ptime$-hard. For full causal distance ($N-1$ cuts) the companion paper~\cite[Theorem~13.1]{CORE} gives an exact identity with unbounded-alternation stochastic satisfiability and hence $\PS$-completeness; Theorem~\ref{thm:exact-ssat-id} is the bounded-alternation analogue for a fixed number of cuts, with a different gadget.

Fix $k\ge 1$, block lengths $n_1,\dots,n_k\ge 1$ and $m_1,\dots,m_k\ge 1$, and put $n\defeq\sum_{j=1}^k n_j$ and $M\defeq\sum_{j=1}^k m_j$. Given a Boolean circuit $\Phi(x_1,\dots,x_k; y_1,\dots,y_k)\in\{0,1\}$ (where $x_j\in\{0,1\}^{n_j}$ and $y_j\in\{0,1\}^{m_j}$), its \emph{$k$-alternation Stochastic SAT failure value} is
\[
 \mathrm{fail}_k(\Phi) \;\defeq\; \E_{x_1}\min_{y_1}\E_{x_2}\min_{y_2}\cdots\E_{x_k}\min_{y_k}\,\mathbf{1}\bigl[\Phi(x_1,\dots,x_k; y_1,\dots,y_k)=0\bigr],
\]
where $x_j\sim U_{n_j}$ and $y_j$ ranges over $\{0,1\}^{m_j}$; equivalently,
\[
 \mathrm{fail}_k(\Phi) \;=\; \min_{\text{causal }\tilde y_1(x_1),\dots,\tilde y_k(x_{\le k})}\Pr_{x_1,\dots,x_k}\Bigl[\Phi\bigl(x_1,\dots,x_k;\, \tilde y_1(x_1),\dots,\tilde y_k(x_{\le k})\bigr)=0\Bigr].
\]
Notice two special cases:
\begin{itemize}[nosep]
\item $\mathrm{fail}_k(\Phi) = 0 \iff \forall x_1\exists y_1\cdots\forall x_k\exists y_k\,\Phi(x;y)=1$ (the canonical $\Pi_{2k}\Ptime$-complete problem, since every $x_j$ has full support).
\item At $k=1$, deciding $\mathrm{fail}_1(\Phi) \le \tau$ is deciding $\Pr_{x_1}[\exists y_1\,\Phi(x_1;y_1)=1] \ge 1-\tau$, a threshold question of the form $\mathsf{C}\exists$; such questions are $\PP^{\NP}$-complete by Tor\'an's characterization $\PP^{\NP}=\mathsf{C}\exists\Ptime$~\cite{Toran91}.
\end{itemize}

\begin{theorem}[Exact Boolean $k$-cut identity for $\SSAT_k$]\label{thm:exact-ssat-id}
Let $k\ge 1$ and let $\Phi$ be a polynomial-size Boolean circuit on $(x_1,y_1,\dots,x_k,y_k)$ with $\sum n_j = n$ and $\sum m_j = M$. On a tape of length $N = n + M + (n + 2)$ partitioned into $k+1$ blocks
\[
 B_1 = (x_1,y_1),\;\; B_2 = (x_2,y_2),\;\; \dots,\;\; B_k = (x_k,y_k),\;\; B_{k+1} = u\in\{0,1\}^{n+2}
\]
with cut set $C = \{t_1,\dots,t_k\}$ separating the $k+1$ blocks, identify $X = (x_1,\dots,x_k)\in\{0,1\}^n$ with an integer $X\in\{0,\dots,2^n-1\}$ and $u\in\{0,1\}^{n+2}$ with an integer $u\in\{0,\dots,4\cdot 2^n - 1\}$. Define polynomial-size Boolean circuits $F,G\colon\{0,1\}^N\to\{0,1\}$ by
\begin{align*}
 F(x_1,y_1,\dots,x_k,y_k, u) &\;\defeq\; \mathbf{1}\!\bigl[u < 4X + 1 + \mathbf{1}[y_1=0^{m_1}\land\cdots\land y_k=0^{m_k}]\bigr], \\
 G(\tilde x_1,\tilde y_1,\dots,\tilde x_k,\tilde y_k, u) &\;\defeq\; \mathbf{1}\!\bigl[u < 4\widetilde X + 2\,\Phi(\tilde x_1,\dots,\tilde x_k; \tilde y_1,\dots,\tilde y_k)\bigr].
\end{align*}
Then
\begin{equation}\label{eq:exact-ssat}
 d_C(F,G) \;=\; \frac{2^M - 1}{4\cdot 2^{n+M}} \;+\; \frac{1}{2\cdot 2^{n+M}}\,\mathrm{fail}_k(\Phi).
\end{equation}
\end{theorem}

\begin{proof}
Rescale the biases at cut $t_k$ by $4\cdot 2^n$: for each leaf $z = (x_1,y_1,\dots,x_k,y_k)$ of $F$ and $\tilde z = (\tilde x_1,\tilde y_1,\dots,\tilde x_k,\tilde y_k)$ of $G$,
\[
\begin{aligned}
 \hat p_F(z) &\defeq 4\cdot 2^n\,p_F(z) = 4X + b(y) \in \{4X+1,\, 4X+2\},\\
 \hat p_G(\tilde z) &\defeq 4\cdot 2^n\,p_G(\tilde z) = 4\widetilde X + a(\tilde z) \in \{4\widetilde X,\, 4\widetilde X+2\},
\end{aligned}
\]
where $b(y) = 2$ if $y=0^M$ and $b(y)=1$ if $y\neq 0^M$, while $a(\tilde z) = 2\Phi(\tilde z)\in\{0,2\}$. Since $d_C(F,G)$ is the minimum of $\frac{1}{4\cdot 2^n}\E_{(z,\tilde z)\sim\sigma}|\hat p_F(z) - \hat p_G(\tilde z)|$ over deterministic $C$-causal bijections $\sigma = (\sigma_1,\dots,\sigma_k)$ (each $\sigma_j$ being a bijection on $\{0,1\}^{n_j+m_j}$ conditioned on blocks $1,\dots,j-1$), we examine $|\hat p_F(z) - \hat p_G(\tilde z)|$ pointwise for every pair $(z,\tilde z)$:
\begin{itemize}[nosep]
\item \emph{Non-special leaf $y\neq 0^M$ ($b(y)=1$):}
  \begin{itemize}[nosep]
  \item If $\widetilde X = X$, then $|\hat p_F(z)-\hat p_G(\tilde z)| = |1 - a(\tilde z)| = 1$ for \emph{both} $a(\tilde z)=0$ and $a(\tilde z)=2$.
  \item If $\widetilde X \neq X$, then $|4(X-\widetilde X) + 1 - a(\tilde z)| \ge 4|X-\widetilde X| - 1 \ge 3 > 1$.
  \end{itemize}
  Hence $|\hat p_F(z)-\hat p_G(\tilde z)| \ge 1$ \emph{always}, with equality iff $\widetilde X = X$.
\item \emph{Special leaf $y = 0^M$ ($b(y)=2$):}
  \begin{itemize}[nosep]
  \item If $\widetilde X = X$ and $\Phi(\tilde z)=1$ ($a(\tilde z)=2$), then $|\hat p_F(z)-\hat p_G(\tilde z)| = 0$.
  \item If $\widetilde X = X$ and $\Phi(\tilde z)=0$ ($a(\tilde z)=0$), then $|\hat p_F(z)-\hat p_G(\tilde z)| = 2$.
  \item If $\widetilde X \neq X$, then $|4(X-\widetilde X) + 2 - a(\tilde z)| \ge 4|X-\widetilde X| - 2 \ge 2$.
  \end{itemize}
  Hence $|\hat p_F(z)-\hat p_G(\tilde z)| \ge 2\bigl(1 - \mathbf{1}[\widetilde X=X\land \Phi(\tilde z)=1]\bigr)$ \emph{always}, with equality whenever $\widetilde X=X$.
\end{itemize}

\emph{Lower bound.} Let $\sigma = (\sigma_1,\dots,\sigma_k)$ be any $C$-causal bijection. Summing the two pointwise lower bounds over all $2^{n+M}$ leaves $z=(X,y)$ yields
\[
 \sum_{X,y} |\hat p_F(X,y) - \hat p_G(\sigma(X,y))|
 \;\ge\; 2^n(2^M - 1) \;+\; 2\sum_{X\in\{0,1\}^n} \bigl(1 - \mathbf{1}[\widetilde X(X,0^M)=X \land \Phi(\sigma(X,0^M))=1]\bigr).
\]
Restricting $\sigma$ to the special trajectory $y_1=0^{m_1},\dots,y_k=0^{m_k}$ defines causal functions $\tilde y_j^*(x_1,\dots,x_j)$ for $j=1,\dots,k$ (since at block $j$, the previous blocks $(x_{<j}, 0^{m_{<j}})$ depend only on $x_{<j}$). Whenever $\widetilde X(X,0^M) = X$ and $\Phi(\sigma(X,0^M))=1$, we have $\Phi(X;\tilde y^*(X)) = 1$. Therefore the second term is at least $2\cdot 2^n\,\mathrm{fail}_k(\Phi)$. Dividing by $4\cdot 2^n \cdot 2^{n+M}$ proves the ``$\ge$'' direction of~\eqref{eq:exact-ssat}.

\emph{Upper bound.} Let $\tilde y_1^*(x_1),\dots,\tilde y_k^*(x_{\le k})$ be optimal causal functions attaining $\mathrm{fail}_k(\Phi)$. Define $\sigma_j$ on block $j$ (given $x_{<j}$) to keep $\tilde x_j = x_j$ identically and act on $y_j\in\{0,1\}^{m_j}$ by the simple transposition swapping $0^{m_j} \leftrightarrow \tilde y_j^*(x_{\le j})$ (fixing all other $y_j$). This is a valid $C$-causal bijection preserving $\widetilde X = X$ on every leaf, so every leaf with $y\neq 0^M$ pays exact cost $1$ and every leaf $(X,0^M)$ pays exact cost $2\mathbf{1}[\Phi(X;\tilde y^*(X))=0]$, attaining~\eqref{eq:exact-ssat} with exact equality.
\end{proof}

\begin{corollary}[Climbing $\PH$ and $\CH$ with exact-threshold Boolean $k$-cut distance]\label{cor:ch-climb}
Write $\SSAT_k$ for the problem of deciding $\mathrm{fail}_k(\Phi)\le\tau$ for a circuit $\Phi$ and a rational $\tau$. For every fixed $k\ge 1$, deciding $d_C(F,G)\le\theta$ for succinct Boolean circuits $F,G\colon\{0,1\}^N\to\{0,1\}$ with $k$ cuts is $\SSAT_k$-hard under polynomial-time many-one reductions (by~\eqref{eq:exact-ssat}, with $\theta$ the affine image of $\tau$); in particular:
\begin{enumerate}[nosep,label=(\alph*)]
\item At $k=1$ cut, deciding $d_{\{t\}}(F,G)\le\theta$ is $\PP^{\NP}$-hard (and $\Pi_2\Ptime$-hard), whereas $1/\poly(N)$-approximation lies in $\BPP$ (Theorem~\ref{thm:1cut-bpp}).
\item For every fixed $k\ge 1$, deciding $d_C(F,G) \le \frac{2^M-1}{4\cdot 2^{n+M}}$ is $\Pi_{2k}\Ptime$-hard.
\end{enumerate}
\end{corollary}

At one cut there is an upper bound in the third level of Wagner's counting hierarchy $\CH$~\cite{Wagner86}.

\begin{proposition}[Counting-hierarchy upper bound for exact $1$-cut Boolean distance]\label{prop:1cut-ch-upper}
Given succinct Boolean circuits $F,G\colon\{0,1\}^N\to\{0,1\}$, a cut $t\in[N-1]$, and a rational threshold $\theta$, deciding $d_{\{t\}}(F,G)\le\theta$ lies in $\PP^{\PP^{\PP}} \subset \CH$.
\end{proposition}
\begin{proof}
Put $r \defeq N - t$. For every $p\in\{0,1\}^t$, $p_F(p) = 2^{-r}\#F_p$ where $\#F_p = \#\{y\in\{0,1\}^r : F(p,y)=1\}\in\{0,1,\dots,2^r\}$. Writing $A_j \defeq \#\{p\in\{0,1\}^t : \#F_p > j\}$ and $B_j \defeq \#\{q\in\{0,1\}^t : \#G_q > j\}$ for $j\in\{0,1,\dots,2^r-1\}$, integrating the step-function CDF difference in~\eqref{eq:1cut-w1} yields the exact integer identity
\[
 2^N\,d_{\{t\}}(F,G) \;=\; \sum_{j=0}^{2^r-1}\bigl|A_j - B_j\bigr| \;=\; \sum_{j=0}^{2^r-1} s_j\,(A_j - B_j),
\]
where $s_j \defeq \mathbf{1}[A_j \ge B_j] - \mathbf{1}[A_j < B_j] \in \{-1,+1\}$. Observe the oracle tower:
\begin{enumerate}[nosep,label=(\arabic*)]
\item Given $(p,j)$, deciding $\#F_p > j$ (resp.\ $\#G_q > j$) is a single $\PP$ query.
\item Given $j\in\{0,\dots,2^r-1\}$, deciding $A_j \ge B_j$ (i.e., computing the sign $s_j$) compares the counts of accepting $p$'s and $q$'s for two $\PP$ predicates, which is a single $\PP^{\PP}$ query.
\item Finally, $2^N d_{\{t\}}(F,G) = \sum_{j,p} s_j \mathbf{1}[\#F_p > j] - \sum_{j,q} s_j \mathbf{1}[\#G_q > j]$ is a difference of two sums over $(j,p)$ and $(j,q)$ of predicates computable in $\Ptime^{\PP^{\PP}}$. Comparing this integer sum against $\lfloor 2^N\theta\rfloor$ is therefore decidable in $\PP^{\PP^{\PP}}$. \qedhere
\end{enumerate}
\end{proof}

The companion manuscript~\cite{PRIV} shows that this upper bound is tight: the exact-threshold one-cut Boolean problem is $\PP^{\PP^{\PP}}$-complete.

\section{Open problems}\label{sec:open}

\begin{problem}[exact complexity of two-sided constant-gap $1$-cut distance]\label{prob:twosided}
Theorems~\ref{thm:twosided-am-hard} and~\ref{thm:anycut-pspace} place two-sided constant-gap $1$-cut distance ($d_{\{t\}}\le1/3$ versus $d_{\{t\}}\ge2/3$ at $t=\lfloor N/2\rfloor$) between $\AM$-hardness and $\PS$. Is it in $\AM$ (hence $\AM$-complete), or is it $\coNP$-hard, $\Pi_2\Ptime$-hard, or $\PS$-complete?
\end{problem}

\begin{problem}[exact-zero $k$-cut distance versus $\SZK$]\label{prob:exact-zero}
For constant $k\ge0$ and $\delta$ as in Theorem~\ref{thm:exact-zero-hard}, distinguishing $d_C(F,G)=0$ from $d_C(F,G)\ge\delta$ is in $\SZK$ and $\pcHVPZK$-hard. Theorem~\ref{thm:bb-zero-barrier} rules out black-box reductions with polynomially many queries from $\mathrm{SD}^{2^{-n},1-2^{-n}}$ on samplers with at least $n+O(\log n)$ random bits, already at $k=0$, while the example after it gives a reduction for samplers with exactly $n$ random bits. Is the problem $\SZK$-hard by other means, or strictly easier than $\SZK$?
\end{problem}

\begin{problem}[exact cut threshold from $\SZK$ to $\PS$]\label{prob:threshold}
For circuits of size $S$, the constant-gap $k$-cut problem of Theorem~\ref{thm:kcut-szk} is $\SZK$-complete for $k=O(1)$, has quasi-polynomial-time statistical zero-knowledge proofs for $k=O(\log S)$ (Corollary~\ref{cor:kcut-barriers}(b)), and $\PS$-complete for $k=S^\alpha$ ($\alpha>0$)~\cite{CORE}. Does $\PS$-completeness already occur at $k=\omega(\log S)$, or is there an intermediate hierarchy of interactive proof classes at $k=\Theta(\log S)$?
\end{problem}

\begin{problem}[white-box Boolean distance at $\log^* N$ cuts]\label{prob:whitebox-logstar}
Corollary~\ref{cor:logstar-cut} gives an exponential black-box lower bound at constant gap and $k=\log^*N+O(1)$ cuts. For circuits given as input, does constant-gap Boolean $k$-cut distance become $\SZK$-hard, $\NP$-hard or $\PS$-hard at $k=\Theta(\log^* N)$ or $k=\Theta(\log N)$ cuts?
\end{problem}

\begin{problem}[exact $k$-cut Boolean distance inside $\CH$]\label{prob:1cut-ch}
Corollary~\ref{cor:ch-climb}(a) and Proposition~\ref{prop:1cut-ch-upper} place the exact-threshold one-cut Boolean problem between $\PP^{\NP}$-hardness and $\PP^{\PP^{\PP}}$, and the companion manuscript~\cite{PRIV} closes this gap: the problem is $\PP^{\PP^{\PP}}$-complete. More cuts remain open. For fixed $k\ge2$, is the exact $k$-cut threshold problem in $\CH$, as exact zero testing is (it lies in $\mathsf E_{k+1}$; see Section~\ref{sec:intro})?
\end{problem}

\begin{problem}[query complexity of one-cut Boolean distance]\label{prob:1cut-query}
Theorem~\ref{thm:1cut-bpp} uses $O(\eps^{-4})$ non-adaptive queries, and $\Omega(\eps^{-2})$ are needed already at $k=0$. Can adaptive allocation of suffix queries reach $\widetilde O(\eps^{-3})$, or is $\Theta(\eps^{-4})$ the answer? At the top of the tower for $k\ge2$, is the right argument $\Theta(1/\eps)$ or a larger polynomial?
\end{problem}

\section{Machine checks}\label{sec:checks}

The script \texttt{check\_multibit\_kcut.py} recomputes the following by exact enumeration on small instances. The $k$-cut distance by exact assignment at every level, with monotonicity in $C$, the triangle inequality and agreement with the automorphism distance at $C=[N-1]$ (60 pairs), and the pigeonhole embedding of Theorem~\ref{thm:kcut-szk} (40 instances). Lemma~\ref{lem:one-step}: the Lipschitz bound, the K\"onig defect sets, the lower bound and the explicit event $E$ (840 instance and threshold pairs). Theorem~\ref{thm:kcut-tree}: part (b) for one cut with the stated $s_1$ and $m\in\{1,2\}$, computed exactly on count vectors; part (a) for two cuts; part (c) on a grid. The exact $\chi^2$ and total variation identities of Theorems~\ref{thm:ingster-tight} and~\ref{thm:twosided-barrier} by brute force, their off-diagonal moment bounds against exact binomial sums, and the final inequality of Theorem~\ref{thm:twosided-barrier}(b) at the stated threshold on $t$. Lemma~\ref{lem:sinkhorn-log}(a)--(c) on 30 random matrices, and the nested procedure of Theorem~\ref{thm:anycut-pspace} against the exact two-cut distance. A second script, \texttt{check\_multibit\_kcut\_part2.py}, computes the samplers of Theorem~\ref{thm:exact-zero-hard} exactly for the graph-isomorphism protocol on three vertices (distance $0$ on an isomorphic pair and $\frac18=\frac1{2R}$ on a non-isomorphic pair), verifies the slice-polynomial degree bound behind Theorem~\ref{thm:bb-zero-barrier} on random adaptive tests, checks the identity of Lemma~\ref{lem:3xor-1cut} by exact assignment on ten random 3-XOR families, and checks the parameter arithmetic of Theorem~\ref{thm:twosided-am-hard}. A third script, \texttt{check\_multibit\_kcut\_boolean.py} (47 checks), covers Section~\ref{sec:boolean}: equation~\eqref{eq:1cut-w1} against the assignment solver; the expectation bounds in the proof of Theorem~\ref{thm:1cut-bpp} by simulation, and the full estimator at $\eps=\frac14$; Lemma~\ref{lem:rs-hadamard-bias} (Hamming bounds for all colour pairs for $m\le5$, the exact identity $d=\Ham/(2M_0^2)$ for $m\le3$); the sandwiches in the proof of Theorem~\ref{thm:k23-transition}; Theorem~\ref{thm:exact-ssat-id} exactly for $k=1,2,3$; the counting identity of Proposition~\ref{prop:1cut-ch-upper}; the constants of Lemma~\ref{lem:tower-packing} and its inductive step on a toy family; and, for Theorem~\ref{thm:tower-lower}, exhaustive enumeration with $M^*\in\{4,6\}$ showing that collision-free transcripts have equal conditional laws and that the advantage is at most the collision bound. A fourth script, \texttt{check\_multibit\_kcut\_review.py}, checks the example after Theorem~\ref{thm:bb-zero-barrier} in exact arithmetic (the output laws of the two circuits and the formula for their distance, for all pairs of laws at $n=2$ and for 6000 pairs at $n=3$; distance $0$ on Yes instances and at least $\frac3{32}$ on No instances) and the degree bound in the proof of Theorem~\ref{thm:bb-zero-barrier}(b) on 150 random adaptive reductions. These checks test the inequalities on small cases; they do not replace the proofs.

\section*{Use of AI tools}
The author used Claude (Anthropic), a large language model, throughout this work: to develop and write out proofs from the author's notes, to draft and edit the text, to write and run the scripts that check the small cases, and to check the references. The author reviewed every statement and proof and takes full responsibility for the content.

\section*{Conflicts of interest}
The author declares no conflicts of interest.

\end{document}